\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage[expansion=false]{microtype}
\fi
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
  pdftitle={Quantum period rigidity and sharp cutoffs for smooth toric Fano varieties}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\theoremstyle{definition}
\newtheorem{ex}[lem]{Example}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\NN}{\mathbb Z_{\geq 0}}
\newcommand{\PP}{\mathbb P}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\mcB}{\mathcal B}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ind}{\mathbf{1}}
\title{Quantum period rigidity and sharp cutoffs\\for smooth toric Fano varieties}
\author{Yexu Xing}
\date{}

\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip
\begin{abstract}
We determine sharp degree cutoffs for reconstructing smooth projective
toric Fano varieties from their regularized quantum periods. For two $n$-folds of Picard
rank two, the optimal inclusive cutoff is $\lfloor n^2/4\rfloor+2$
for $n\ge3$. If only one rank is prescribed to be two, the optimal
cutoff is $\lfloor(n+1)^2/4\rfloor+1$ for all sufficiently large $n$.
A rank-three subdivision supplies the sharp pair. The upper bound
recovers integer multiplicities from approximate coefficient ratios.
Only finitely many rank-two targets can have a nonisomorphic
competitor with the same full period.

For a family of generalized Bott manifolds of fixed rank $r\ge3$
we give the exact cutoff. Its growth as $(n/r)^r$ excludes every
uniform bound of smaller order. For general toric Fano varieties
we give a finite test for equality of periods using the quantum
connection. The period also determines the anticanonical degree
and certain other Chern numbers. We compute sharp cutoffs in dimensions
three through eight. General injectivity and the proposed upper
bound of order $n^r$ remain open.
\end{abstract}

\section{Introduction and main results}\label{sec:problem}

Reconstruction from a quantum period involves two distinct problems.
The first is injectivity of the map from varieties to series. The second
is to bound the length of the common prefix of two distinct series.
In Picard rank two we can quantify the difference between
knowing the rank of both varieties and knowing the rank of just one.
Theorems~\ref{thm:two} and~\ref{thm:optimal} give sharp thresholds
in these two settings. Theorem~\ref{thm:tower} supplies a necessary
growth rate in every fixed higher rank, and Theorem~\ref{thm:finite}
tests equality of series in general.

\paragraph{Conventions.}
We work over $\C$. A toric Fano variety here is a smooth projective variety $X$
with a dense torus $(\C^\times)^n$, whose action extends to $X$, and with ample
anticanonical divisor $-K_X$. We take $n=\dim X\ge1$ and write
$r=\rho(X)=\operatorname{rank}\operatorname{Pic}(X)$. Isomorphisms are
isomorphisms of varieties. For each $n\ge1$, let $\mathcal F_n$ contain one representative
of each isomorphism class of toric Fano $n$-folds. Put
\[
 \mathcal F=\bigcup_{n\ge1}\mathcal F_n,\qquad
 \mathcal F_{n,r}=\{X\in\mathcal F_n:\rho(X)=r\}.
\]
We identify a variety with its representative when specifying a class.
All dimensions, ranks, indices and degrees of coefficients are integers.
We write $\NN=\{0,1,\ldots\}$. Empty sums and products are $0$ and $1$,
respectively. Unrestricted indices in a sum or product run over the full
index set of the displayed list. We use natural logarithms unless a
base is indicated.
In a lattice basis let $v_1,\ldots,v_s\in\Z^n$ be the primitive generators of
the one-dimensional cones of the fan of $X$. Thus $s=n+r$.
For $u\in\NN^s$ put $|u|=\sum_{\ell=1}^s u_\ell$ and $u!=\prod_{\ell=1}^s u_\ell!$.
With $t$ a formal variable we use the toric formula for the ordinary
and regularized quantum periods
\begin{equation}\label{eq:period}
 G_X(t)=\sum_{d\ge0}g_d(X)t^d,\qquad
 g_d(X)=\sum_{\substack{u\in\NN^s,\ |u|=d\\\sum_{\ell=1}^s u_\ell v_\ell=0}}\frac1{u!},
 \qquad \widehat G_X(t)=\sum_{d\ge0}\underbrace{d!\,g_d(X)}_{c_d(X)}t^d .
\end{equation}
For $w\in\Z^n$ put $x^w=\prod_{j=1}^n x_j^{w_j}$, and write $\CT$ for
extraction of the coefficient of $x^0$. The multinomial formula gives
\[
 f_X(x)=\sum_{\ell=1}^s x^{v_\ell},\qquad c_d(X)=\CT(f_X^d).
\]
Section~\ref{sec:relations} recalls the geometric justification of \eqref{eq:period}.

\paragraph{Inclusive cutoffs.}
For a formal Laurent series $F$ let $[t^j]F$ denote its coefficient of $t^j$
and $\ord_0F=\min\{j\in\Z:[t^j]F\ne0\}$, with $\min\varnothing=\infty$.
For $b\in\NN$ set $\Pi_b(X)=(c_0(X),\ldots,c_b(X))$.
Agreement through degree $b$ means
\[
 \Pi_b(X)=\Pi_b(Y)
 \quad\Longleftrightarrow\quad
 G_X-G_Y\in t^{b+1}\Q[[t]].
\]
Thus the cutoff $b$ includes $b+1$ coefficients. For $\mathcal S\subseteq\mathcal F$ put
\[
 N(\mathcal S)=\min\{b\in\NN:\ \forall X,Y\in\mathcal S,\
 \Pi_b(X)=\Pi_b(Y)\ \Longrightarrow\ X\simeq Y\}.
\]
In particular $N(n,r)=N(\mathcal F_{n,r})$, and $N(\mathcal S)=0$ if
$|\mathcal S|\le1$. The following two assertions remain open in full generality.
\[
 \begin{aligned}
 &\forall X,Y\in\mathcal F,\qquad \widehat G_X=\widehat G_Y
     \ \Longrightarrow\ X\simeq Y,\\
 &\forall r\ge2\quad\exists\kappa_r>0\quad\forall n\ge1,\qquad
       N(n,r)\le\kappa_r n^r .
 \end{aligned}
\]
We first settle both assertions within Picard rank two.

\begin{mainthm}\label{thm:two}
If $X,Y$ both have Picard rank two, equality of their regularized quantum
periods implies $X\simeq Y$, even without a prescribed dimension. Moreover,
\[
 N(2,2)=2,\qquad N(n,2)=\lfloor n^2/4\rfloor+2\quad(n\ge3).
\]
\end{mainthm}
The proof in Section~\ref{sec:two} recovers the twisting integers of a
projective bundle from consecutive coefficient ratios. A large maximum
twist leaves little room for the other twists, which limits the number
of ratios needed.

\paragraph{A family in higher rank.}
For $r\ge3$ let $d_1,\ldots,d_r$ be positive integers with sum $n$.
Take a basis $e_{ik}$ of $\Z^n$ indexed by $1\le i\le r$ and
$1\le k\le d_i$. Choose a strictly upper triangular matrix
$A=(a_{ij})\in\NN^{r\times r}$ with $A_i=a_{i,i+1}\ge1$ for $i<r$.
Write $\mathcal J_j=\{0\}\cup\{k\in\Z:2\le k\le d_j\}$. For $i<r$ take integers
$b_{ik}$ indexed by $k\in \mathcal J_{i+1}$ and impose
\begin{equation}\label{eq:conditions}
 b_{i0}=0,\quad 0\le b_{ik}\le A_i,\qquad
 R_i=\sum_{k\in \mathcal J_{i+1}} b_{ik},\qquad R_i+\sum_{j=i+1}^ra_{ij}\le d_i .
\end{equation}
Put $R_r=0$. Block $i$ consists of its basis vectors and
\begin{equation}\label{eq:fan}
 v_i^0=-\sum_{k=1}^{d_i}e_{ik}+\sum_{j=i+1}^ra_{ij}e_{j1}
                 +\sum_{k=2}^{d_{i+1}}b_{ik}e_{i+1,k},
\end{equation}
omitting the last sum at $i=r$. Maximal cones omit exactly one vector
per block. These generalized Bott manifolds are iterated projective
bundles of sums of line bundles. Twists into the next block can occupy
several coordinates. All more distant twists use the first coordinate.

Define $h_r=1+d_r$ and $h_i=1+d_i-R_i+\sum_{j=i+1}^ra_{ij}(h_j-1)$ for
$i<r$. Call row $i<r$ \emph{simple} if $A_i=1$ and $a_{ij}=0$ for
$j>i+1$. Call it \emph{scalar} if $R_i=0$, and a \emph{vector row}
otherwise. Let $\mcB(n,r)$ consist of these varieties subject to
\begin{equation}\label{eq:gap}
\begin{aligned}
 h_i-h_{i+1}&>h_{i+3} &&\text{for nonsimple }i\le r-3,\\
 h_i&>2h_{i+1} &&\text{for vector rows }i\ge2,\\
 h_i&\ge2h_{i+1} &&\text{for nonsimple }i\text{ preceding a vector row}.
\end{aligned}
\end{equation}
Only rows $1\le i<r$ are tested. Simplicity is independent of $R_i$.
In the last line a later vector row means some $j$ with $i<j<r$ and $R_j>0$.
The conditions separate the required samples from unwanted earlier
terms. They hold if every $A_i\ge2$. If all rows are scalar, the first
condition suffices and is automatic when $r\le4$ or $a_{ij}=0$ for $j>i+3$.

For any positive tuple put $H_r=1+d_r$ and $H_i=1+d_i H_{i+1}$ for $i<r$.
Let $\mathcal D(n,r)=\{d\in\Z_{\ge1}^r:\sum_{i=1}^r d_i=n,\ d_1\ge2\}$. With the empty maximum equal to zero define
\begin{equation}\label{eq:bound}
 T(n,r)=\max_{(d_1,\ldots,d_r)\in\mathcal D(n,r)}
       \bigl(1+(d_1-1)H_2+H_3\bigr).
\end{equation}

\begin{mainthm}\label{thm:tower}
The regularized quantum period determines the variety on the union of all
$\mcB(n,r)$, all Picard rank two varieties in our setting, and all projective
spaces. For every $r\ge3$ and $n\ge r$,
\[
 N(\mcB(n,r))=T(n,r)\le N(n,r),\qquad
 T(n,r)=(n/r)^r+O_r(n^{r-1})\quad(n\to\infty,\ r\text{ fixed}).
\]
\end{mainthm}
Here $O_r$ allows the implied constant to depend only on $r$. Section~\ref{sec:towers} proves
the formula. In particular $o(n^r)$ cannot suffice even for unequal periods.

\paragraph{A finite test in general.}
Let $b(X)=\sum_{k=0}^{\dim X}\dim_\C H^{2k}(X,\C)$ be the total even
Betti number. For integers $n,r\ge1$ set
\[
 V(n,r)=\binom{\lfloor n/2\rfloor+r}{r}+\binom{\lceil n/2\rceil-1+r}{r},\qquad B(n,r)=\binom{2V(n,r)}{2}.
\]
\begin{mainthm}\label{thm:finite}
Let $X,Y\in\mathcal F$, possibly of different dimensions and ranks.
If their periods differ, then
\[
 \ord_0(\widehat G_X-\widehat G_Y)\le\binom{b(X)+b(Y)}{2}.
\]
If $X,Y\in\mathcal F_{n,r}$, agreement through $B(n,r)$ is equivalent to equality of the full periods.
There is a finite algorithm computing $N(n,r)$, including the possible
value $\infty$.
\end{mainthm}
Section~\ref{sec:finite} gives the finite formula using the quantum connection.
The test costs $O_r(n^{2r})$ coefficients. The test detects equality of the series. To deduce a finite
reconstruction cutoff one also needs injectivity.

\paragraph{Recognition without knowing the rank.}
Put $q(X)=\ord_0(G_X-1)$ and $P_X=\conv\{v_1,\ldots,v_s\}$,
the convex hull of the ray generators.
For $q\ge2$ put $J_q(t)=\sum_{k\ge0}t^{qk}/(k!)^q$.
In rank two write $q=q(X)$ and $L=\ord_0(G_X-J_q)$.
Section~\ref{sec:two} gives an explicit formula for $L$.

\begin{mainthm}\label{thm:recognition}
For $n$-folds $X,Y$ of possibly different ranks, agreement through the
indicated degree implies $X\simeq Y$ in each of the following cases.
\begin{enumerate}\setlength{\itemsep}{0pt}
\item If $X=(\PP^{q-1})^m$ with integers $q\ge2$ and $m\ge1$, degree $mq-1$ suffices.
\item If $X$ has Picard rank two and $q<L\le2q$, degree $L+q$ suffices.
\item Suppose $X=\PP_{\PP^{p-1}}(\mathcal O^{\oplus(q-1)}\oplus\mathcal O(A))$
for integers $2\le A<p$ and $q\ge2$. Here $\mathcal O(A)$ is the
degree-$A$ twist and projectivization parametrizes one-dimensional quotients.
If $A=\lfloor(L-1)/q\rfloor$, degree $L+q-1$ suffices.
\item If $n\ge6$ and $q(X)\ge n-1$, degree $2n-1$ suffices.
This last bound is optimal even with both varieties of Picard rank three.
\end{enumerate}
For equality of full periods the dimension assumption can be dropped.
\end{mainthm}
Sections~\ref{sec:relations}--\ref{sec:double} construct complete
subfans from the first relations. Section~\ref{sec:high} uses the
classification of Araujo et al.~\cite{ABC} to prove part~4.

\paragraph{Symmetry.}
Call $P_X$ centrally symmetric if $P_X=-P_X$, and pseudo-symmetric if
it has a facet $F$ with $-F$ also a facet. Let $\mathcal S(n,r)$ be the
class in dimension $n$ and rank $r$ with pseudo-symmetric $P_X$.

\begin{mainthm}\label{thm:symmetry}
The full period detects central symmetry among all toric Fano varieties
and determines $X$ within the pseudo-symmetric class, without prescribing
dimension or rank. Thus if $P_X$ is centrally symmetric, any $Y$ with
the same period is isomorphic to $X$. For $m=\lfloor n/2\rfloor$ and
$\sigma=r-n$ one has
\[
 N(\mathcal S(n,r))=
 \begin{cases}
  2(m-\lceil \sigma/2\rceil)+1,&1\le \sigma\le 2m-2,\\
  0,&\text{otherwise}.
 \end{cases}
\]
\end{mainthm}
The proof in Section~\ref{sec:symmetry} separates the factors in a product
decomposition by two coefficients of a formal logarithm.

\paragraph{Rank-two targets in growing dimension.}
By the classification
recalled in Section~\ref{sec:two}, a rank-two target can be written as
\[
 X=\PP_{\PP^{p-1}}\Bigl(\bigoplus_{j=1}^q\mathcal O(a_j)\Bigr),\qquad
 2\le p,q,\quad 0=a_1\le\cdots\le a_q=A,\quad \sum_{j=1}^q a_j<p ,
\]
where all parameters are integers. For a product take $q\le p$, and in every case $n=p+q-2$.
Then $q=q(X)$ and $L=p+\sum_{j=1}^q(A-a_j)$. When $L>q$, set
\begin{equation}\label{eq:scale}
 M=\lfloor(L-1)/q\rfloor,\qquad h=L-qM,\qquad g=p-h.
\end{equation}
In particular $1\le h\le q$. The integer $M$ counts the positive
multiples of $q$ strictly below $L$.

\begin{mainthm}\label{thm:bundle}
Let $X$ be the rank-two target above with $L>q$ and let $Y$ be an
arbitrary toric Fano variety in our setting with $\dim Y=\dim X$.
Agreement through $2L$ implies $X\simeq Y$ if at least one of
the following conditions holds:
\[
 A\le1,\qquad q\le3,\qquad M\le2,\qquad p\le2(M+h)-2,
 \qquad \log M>q-1+\frac{\log 3}{M}.
\]
In particular every product of two positive-dimensional projective
spaces is determined by its full period among all toric Fano varieties.

There is an absolute constant $C$ such that if $X\not\simeq Y$ but their
periods agree through $2n^2$, then $M\ge3$ and
\begin{equation}\label{eq:uniform}
 \log(n+1)\le C\,\frac{M\log\log(3M)}{\log(2M)} .
\end{equation}
For each fixed $M$, only finitely many pairs $(p,q)$ can admit a target
with a nonisomorphic competitor of the same full period, even without
prescribing the competitor's dimension.
\end{mainthm}
The equal-factor case uses Theorem~\ref{thm:recognition}\,(1).
In Sections~\ref{sec:recognition}--\ref{sec:asym} we bound the number of
contributing relations, then use their pairwise sums and a lower bound
for linear forms in logarithms. Inequality~\eqref{eq:uniform} gives a lower bound
on the growth of $M$ in any unbounded sequence of exceptions.

\paragraph{Cost of leaving the competitor's rank unspecified.}
For a rank-two target and an arbitrary competitor of the same dimension set
\[
 N_{2,*}(n)=\min\{b\in\NN:\ \forall(X,Y)\in\mathcal F_{n,2}\times\mathcal F_n,\
 \Pi_b(X)=\Pi_b(Y)\ \Longrightarrow\ X\simeq Y\}.
\]

\begin{mainthm}\label{thm:optimal}
For every $n\ge3$,
\[
 N_{2,*}(n)\ge 1+\left\lfloor\frac{(n+1)^2}{4}\right\rfloor .
\]
Equality holds for all sufficiently large $n$. Up to isomorphism
there are only finitely many pairs $(X,Y)$ with $X\not\simeq Y$,
$\rho(X)=2$ and equal full periods, even allowing all dimensions and ranks for $Y$.
\end{mainthm}
Sections~\ref{sec:large} and~\ref{sec:optimal} exclude unbounded $M$
by recovering integer multiplicities from approximate coefficient ratios.
A subdivision giving a rank-three competitor proves sharpness.
An explicit sufficient starting dimension is given at the end of
Section~\ref{sec:optimal}.

\paragraph{Numerical invariants without a rank assumption.}
Write $\mathsf c_j=c_j(TX)\in H^{2j}(X,\Q)$ for the Chern classes of the
tangent bundle, using sans serif letters to distinguish them from the
period coefficients. For formal Chern roots $\xi_i$, defined by
$\prod_{i=1}^n(1+\xi_i z)=1+\sum_{j=1}^n \mathsf c_jz^j$, put
$\widehat\Gamma_X=\prod_{i=1}^n\Gamma(1+\xi_i)\in H^{\rm even}(X,\C)$
by Taylor expansion through degree $2n$. For a sum of homogeneous classes
$\eta=\sum_{j=0}^n\eta_{2j}$, with $\eta_{2j}\in H^{2j}(X,\C)$, we use
$\int_X\eta=\langle\eta_{2n},[X]\rangle$.

\begin{mainthm}\label{thm:chern}
The full period determines the polynomial
$P_X^\Gamma(\lambda)=\int_X e^{\lambda\mathsf c_1}\widehat\Gamma_X\in\C[\lambda]$. In particular it determines
the anticanonical degree $\int_X \mathsf c_1^n$ and the numbers
$\int_X \mathsf c_1^{n-j}\mathsf c_j$ for $j=2,3$ with $j\le n$.
\end{mainthm}
Section~\ref{sec:transfer} passes from the compact torus integral to a
positive real integral and applies Iritani's toric mirror formula.

\paragraph{Relation to previous work.}
The expectation that periods distinguish Fano varieties motivates the
dimension problem studied by Coates, Kasprzyk and Veneziale
\cite[Theorems 5 and 6]{CKV}. They read dimension from the asymptotics
in their rank-one and rank-two settings. More generally, the local
limit estimate in the proof of \cite[Theorem 4.1, pp.~16--17]{HKL}
applies to the Laurent polynomial following \eqref{eq:period}. Its coefficients
are positive on its support and the convex hull of its exponents
contains zero in its interior by completeness. If $a$ is the greatest
common divisor of the positive $d$ with $c_d(X)\ne0$, the
estimate after multiplying by $(ak)!$ gives constants $C,T>0$ such that
\[
 c_{ak}(X)=T^{ak}k^{-n/2}\bigl(C+O(k^{-1/2})\bigr)
 \quad(k\to\infty).
\]
Indeed every supported degree is divisible by the step in that estimate
and every sufficiently large multiple occurs, so the step is $a$.
Thus $T=\lim_{k\to\infty}c_{ak}^{1/(ak)}$ and
the remaining power of $k$ determines dimension. Writing $\langle z,v\rangle=\sum_{j=1}^n z_jv_j$, the same proof identifies
the rate as
\begin{equation}\label{eq:rate}
 T=\limsup_{d\to\infty} c_d(X)^{1/d}
  =\min_{z\in\R^n}\sum_{\ell=1}^s\exp\langle z,v_\ell\rangle .
\end{equation}
The minimum exists since the ray hull contains a ball about zero, so the
largest exponent grows at least linearly in $\|z\|$. At the minimizer,
$x_j=\exp(z_j)$ gives the unique positive critical point of the Laurent
polynomial used in \cite[p.~16]{HKL}.

The formal-loop approach to mirror symmetry records numerical curve classes in products of theta functions~\cite[Theorems~D and~E]{BILM}. For the full toric boundary of~$X$, the boundary theta functions specialize to the monomials~$x^{v_\ell}$ when all curve variables are set to one. The coefficient of the unit in the $d$th power of their sum is then~$c_d(X)=\CT(f_X^d)$. See~\cite[Corollary~1.4 and Section~11.2]{BLF} for the interpretation of this period formula in symplectic cohomology.

In rank two, Cho, Lee, Masuda and Park \cite[Theorem 1.2]{CLMP}
prove rigidity from an integral cohomology ring isomorphism preserving
the first Chern class. Here the input is a single series.
The reconstruction in Theorems~\ref{thm:two} and \ref{thm:tower}
uses the factorial weights in \eqref{eq:period} to recover the actual
fan parameters. The classification in rank two and the Fano criterion
for the towers supply the geometric input. Theorem~\ref{thm:finite}
uses a different property of the period. From the fundamental solution
of Galkin, Golyshev and Iritani \cite[Section 2.3]{GGI} we obtain
a scalar differential relation and bound the order of a difference
by the degree of a polynomial minor.
For a related multiplicity estimate at an ordinary point see
\cite[Section 2, Theorem 1]{Moura}. At our singular point the sign
of the residue on a lattice of regular vectors is essential.
The preprint~\cite[Theorem~D and Corollary~8.2]{BLFP} proposes a way to recover the small quantum connection in divisor directions, the small~$J$-function and genus-zero two-point descendants from formal loops.

Section~\ref{sec:catalogue} computes the exact cutoffs for each
Picard rank in dimensions three to eight and compares with the
four-dimensional data of \cite{CGKS}. In particular,
\[
 (N(\mathcal F_n))_{n=3}^8=(5,9,11,15,23,31),\qquad
 N_{2,*}(n)=1+\left\lfloor (n+1)^2/4\right\rfloor\quad(3\le n\le8).
\]
Section~\ref{sec:limits} explains the gap between the exponents $r$ and $2r$ by comparing
two variants of the problem.

\section{Relations among rays}\label{sec:relations}

Identify each ray with its primitive generator. On the set
$\mathcal R_X=\{v_1,\ldots,v_s\}$ a multiset is a vector
$u\in\NN^{\mathcal R_X}$. Write
\[
 \operatorname{supp}u=\{x\in\mathcal R_X:u_x>0\},\qquad
 \mathcal V_X(u)=\sum_{x\in\mathcal R_X}u_x x,\qquad
 (\ind_S)_x=\begin{cases}1&x\in S,\\0&x\notin S.\end{cases}
\]
Here $S\subseteq\mathcal R_X$ and $\mathcal V_X$ extends linearly to real
vectors. A relation is a multiset with $\mathcal V_X(u)=0$. Its degree
is its length $|u|$, and its weight is $1/u!$ as in \eqref{eq:period}.
A vector on a subset is extended by zero when needed. Vector inequalities
and positive parts are coordinatewise, with $a_+=\max(a,0)$.

\paragraph{The period formula.}
Write $D_\ell$ for the invariant prime divisor of the ray
$v_\ell$. The divisor sequence and smoothness identify $\operatorname{Pic}(X)$
with the cokernel of $w\mapsto(\langle w,v_\ell\rangle)_\ell$ from the dual
lattice to $\Z^s$, and $-K_X=\sum_{\ell=1}^s D_\ell$
\cite[Theorem 4.1.3, Proposition 4.2.6 and Theorem 8.2.3]{CLS}.
Every maximal cone gives a lattice basis, so the map has rank $n$.
By the integral cohomology presentation
\cite[Theorem 12.4.4]{CLS}, the divisor presentation in degree two gives
$H^2(X,\Z)$, the ring is generated by these classes, and odd cohomology vanishes.
The universal coefficient theorem therefore identifies $H_2(X,\Z)$ with
the dual of $H^2(X,\Z)$, since $H^3(X,\Z)=0$ excludes torsion in $H_2$.
Dualizing gives the identification
\[
 H_2(X,\Z)\ \longrightarrow\ \ker\bigl(\Z^s\longrightarrow\Z^n,\
 u\longmapsto\textstyle\sum_{\ell=1}^s u_\ell v_\ell\bigr),\qquad
 \beta\longmapsto (D_\ell\cdot\beta)_\ell .
\]
The toric mirror formula of Coates, Corti, Galkin and Kasprzyk
\cite[Corollary C.2]{CCGK} applies to smooth toric Fano manifolds in any
dimension. It sums over exactly those classes with $D_\ell\cdot\beta\ge0$
for all $\ell$. The exponent is $-K_X\cdot\beta=|u|$, giving \eqref{eq:period}.

\paragraph{The shortest relation.}
The vertices of $P_X$ are precisely
the given rays' generators, the origin is interior and the fan consists of
the cones over the proper faces. Indeed, for each maximal cone $\sigma$
the integral linear form $\ell_\sigma$ with value one on its basis
satisfies $\ell_\sigma(x)<1$, hence $\ell_\sigma(x)\le0$, on each
other ray $x$ by ampleness
\cite[Lemma 6.1.13 and Theorem 6.1.14]{CLS}. The corresponding simplices
are facets, and completeness covers every radial direction.
For the ample class $-K_X$, the minimum result of Bonala and Cupit-Foutou
\cite[Theorem 1.2 and Section 3.3]{BCF} gives a shortest relation with
entries zero or one by taking all divisor weights equal to one.
Here is a direct fan argument for every minimizer. For disjointness we
use the argument of \cite[Lemma 2.4]{ABC}.

\begin{lem}\label{lem:short}
If $q$ is the least positive degree with $g_q(X)>0$, each relation of
degree $q$ has only entries zero and one. In particular $g_q(X)$ counts
these relations. Every proper subset of a shortest support generates a cone,
and distinct shortest supports are disjoint.
\end{lem}
\begin{proof}
There are nonzero relations, since $-v_\ell$ belongs to some basis cone.
Take a shortest one and regard it as a multiset of vectors with sum zero.
Its support cannot lie in a single cone, since the generators of that cone
are independent. Choose one copy of each distinct vector in the support
and express their sum $w$ in a maximal cone containing it. The coefficients
are nonnegative integers. Their sum is strictly less than the number of
chosen vectors, by applying the linear form of that cone. Replacing the
chosen vectors by this expression gives a shorter relation. It must be
empty, so no copies were left over.

More generally, any multiset not contained in a cone can be shortened
in this way. Its replacement is unique since two cones meet along a
common face and their generators are independent. We call this replacement
the \emph{cone expression} of the sum. Thus for each $w\in\Z^n$ the
unique multiset supported in a cone with lattice sum $w$ has minimum
length among all multisets with that sum.
Shortening a proper subset of a shortest support would leave an omitted
ray, an impossibility. If two different shortest supports meet, remove
their intersection. The two disjoint nonempty remainders have the same
sum and are both cone expressions, again impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recognition}\,(1)]
The rays of $\PP^{q-1}$ are a basis and its negative sum. Thus
$G_X=J_q^m$, since relations on different factors are independent.
For $m\ge2$ the prefix contains $g_q=m$, giving $m$ disjoint supports of
size $q$ in $Y$. For $m=1$ the first degree in $Y$ is at least $q$ and
at most $n+1=q$ by independence of every proper subset. Choose one such
support in that case.

The nonnegative combinations of the $m$ indicator vectors contribute
$J_q^m$, accounting for every term below $mq$ by positivity.
Choose a proper subset in each block. If their union did not generate
a cone, shorten it inside the sum of the $m$ indicators. A ray in every
block would survive, forcing a combination of length at least $mq$.
Thus all these unions generate cones. A maximal choice gives a basis
of size $m(q-1)=n$. In this basis the remaining vector in each block
is the negative sum of the others. These cones form the complete product
fan, which admits no additional cones in the fan of $Y$.
\end{proof}

\section{The sharp threshold in Picard rank two}\label{sec:two}

We use Kleinschmidt's classification \cite[Theorem 1]{K}, in the form
recorded in \cite[pp.~2--3 and Sections 4.1--4.2]{HNS}. Every smooth
projective toric Fano variety of Picard rank two is a projective bundle
\[
 X=\PP_{\PP^{p-1}}\left(\bigoplus_{\ell=1}^q\mathcal O(a_\ell)\right),
 \qquad p,q\ge2,\quad
 0=a_1\le\cdots\le a_q,\quad S=\sum_{\ell=1}^q a_\ell\le p-1 ,
\]
with integer parameters. Here $\mathcal O(a)$ is the degree $a$ twist on
projective space and we use the convention of one-dimensional quotients.
The last inequality is exactly the Fano condition. For a product ($S=0$)
order the factors so that $q\le p$. The dimension is $p+q-2$.

Take basis vectors $e_1,\ldots,e_{p-1},f_2,\ldots,f_q$.
After interchanging the two coordinate blocks in \cite[Section 4.2]{HNS}
(using the product fan when $S=0$),
the remaining rays are $-\sum_{i=1}^{p-1} e_i+\sum_{\ell=2}^q a_\ell f_\ell$
and $-\sum_{\ell=2}^q f_\ell$. Set
\[
 A=a_q,\qquad \beta_\ell=A-a_\ell,\qquad
 L=p+qA-S=p+\sum_{\ell=1}^q\beta_\ell .
\]
In a nonnegative relation the first extra ray and all the $e_i$ have the
same multiplicity $u$. If the last ray has multiplicity $w$, then $f_\ell$
has multiplicity $w-a_\ell u$. Hence $v=w-Au$ ranges freely over $\NN$,
and the multiplicities in the second block are $v+\beta_\ell u$,
including $w$ at $\ell=1$. Thus
\begin{equation}\label{eq:bundle}
 G_X(t)=\sum_{u,v\in\NN}
 \frac{t^{Lu+qv}}{(u!)^p\prod_{\ell=1}^q(v+\beta_\ell u)!}.
\end{equation}

\paragraph{Isolating one value of $u$.}
Since $L\ge1+qA$, we have $L>q$ when $A>0$, and $L=p\ge q$
for products. The first positive degree is therefore $q$. Set
\[
 R_X(t)=G_X(t)-J_q(t),\qquad
 W_X(k)=\prod_{\ell=1}^q\frac{1}{(k+\beta_\ell)!}\quad(k\in\NN),\qquad
 W_X=W_X(0).
\]
This removes exactly the $u=0$ terms, so $\ord_0 R_X=L$, including
when $L=q$. Below $2L$ only $u=1$ remains. Thus
\begin{equation}\label{eq:ratio}
 [t^{L+qk}]R_X=W_X(k)\quad(0\le qk<L),\qquad
 \frac{W_X(k-1)}{W_X(k)}=\prod_{\ell=1}^q(k+\beta_\ell)\quad(k\ge1).
\end{equation}
The number of distinct shifts can be much smaller than $q$.
The next lemma uses this difference.

\begin{lem}\label{lem:log}
Let $z_0,\ldots,z_K$ be distinct nonnegative reals and
$\delta_0,\ldots,\delta_K$ real numbers of sum zero. If
$F(x)=\sum_{j=0}^K\delta_j\log(x+z_j)$ vanishes at $K$ distinct positive
points, then all $\delta_j$ vanish. If also $\sum_{j=0}^K z_j\delta_j=0$ and
$K\ge1$, then $K-1$ such points suffice.
\end{lem}
\begin{proof}
With denominator $\prod_{j=0}^K(x+z_j)$ the numerator of $F'$ has degree at
most $K-1$, or $K-2$ in the second case, by expansion at infinity.
A negative degree bound means the zero polynomial. If $F'$ is nonzero,
$m\ge1$ prescribed zeros give at least $m$ zeros of $F'$.
Indeed, Rolle's theorem gives $m-1$ between them. Beyond the last prescribed
zero, $F$ tends to zero since $\sum_{j=0}^K\delta_j=0$. It attains a nonzero
interior extremum there, as otherwise it would vanish on that whole ray
and $F'$ would be identically zero. The degree bound now forces $F'=0$
in both cases. Its residues are the $\delta_j$.
\end{proof}

\begin{proof}[Proof of the rank-two assertions of Theorem~\ref{thm:two}]
First compare two full periods. They give the same $q,L$. Put $A_*=\max(A_X,A_Y)$, where
$A_X,A_Y$ are the largest twists of the two bundles. Both lists of shifts lie in
$\{0,\ldots,A_*\}$ and $qA_*<L$. Take the differences of their multiplicities
as $\delta_j$ with $z_j=j$. The logarithms of the ratios
in \eqref{eq:ratio} give the required zeros at $1,\ldots,A_*$.
Lemma~\ref{lem:log} recovers the multiset of shifts.
Its maximum is $A$ since $a_1=0$, and $p=L-\sum_{\ell=1}^q\beta_\ell$.
This recovers the normalized bundle.

Now fix $n$. Different values of $q$ are distinguished by degree $n$,
since $q\le n$. A common $q$ fixes $p=n+2-q$. Put
$B=2+q(p-2)$. Only one list can have $A=p-1$, namely a single
nonzero entry $p-1$. Every other list satisfies
\[
 L\le p+(q-1)A\le p+(q-1)(p-2)=B .
\]
Consequently unequal residual degrees are distinguished by $B$.

Suppose the residual degrees agree. Remove one zero shift from each list.
In both shortened lists the integers $A_*-\beta_\ell$ are nonnegative
and have the same sum
\[
 R=p+(q-1)A_*-L,\qquad 0\le R\le p-1-A_* ,
\]
where the upper bound uses the list with maximum twist $A_*$.
Thus the remaining shifts lie in $\{A_*-j:0\le j\le K\}$ with
$K=\min(A_*,R)$. Their counts and sums agree. If $K\le1$ this determines
the lists. Otherwise the second part of Lemma~\ref{lem:log} needs just
$K-1$ ratios, since the deleted factor cancels in each comparison.
They are isolated by $qA_*<L$, and the last degree needed satisfies
\[
 L+q(K-1)\le p-(A_*+R)+q(A_*+R-1)\le 1+q(p-2).
\]
This proves the upper bound since $B=2+q(n-q)\le2+\lfloor n^2/4\rfloor$
and the latter bound is at least $n$ for $n\ge3$.

For $n\ge3$ take $q=\lceil n/2\rceil$, $p=n+2-q$.
The lists with a single nonzero entry $p-2$ and $p-1$, respectively,
have the same $u=0$ part. Their first residual degrees are $B$ and
$B+q-1$. Positivity gives the first difference exactly at $B$,
so the varieties are nonisomorphic. In dimension two the only possibilities
are $p=q=2$ and $a_2=0,1$. Formula~\eqref{eq:bundle} gives $g_2=2,1$,
respectively, and both linear coefficients vanish.
\end{proof}

\begin{ex}\label{ex:sample}
At $p=5$, $q=3$, the twists $(0,0,2)$ and $(0,1,1)$ have
$L=9$ and $6$. The degree-six term from $u=0$ is $1/8$ on both sides.
The second bundle contributes another $1/(1!\,0!\,0!)=1$.
Thus the regularized coefficients are $90$ and $810$.
\end{ex}

\section{The first relations outside a fibre}\label{sec:recognition}

We now allow the competitor $Y$ to have arbitrary rank. Use the notation
of Theorem~\ref{thm:bundle} with $L>q$. Throughout this section assume
agreement in dimension and through $L+Mq$, except where a shorter
prefix is specified. Write $\beta^X$ for the shifts in \eqref{eq:bundle},
$b=\sum_{j=1}^q\beta^X_j$ and $W_X=W_X(0)$. We have $g=qM-b$.
The key is to compare the space left in a maximal cone of $Y$ with
the number of relations needed to supply a missing coefficient.

By Lemma~\ref{lem:short}, $Y$ has a unique shortest support $Q=\{y_1,\ldots,y_q\}$. Subtracting $J_q$ leaves
exactly the terms involving other rays. By \eqref{eq:bundle} the residual
series through our cutoff has only the terms
\begin{equation}\label{eq:isolated}
 W_X(k)t^{L+kq},\qquad W_X(k)=\frac1{\prod_{j=1}^q(\beta^X_j+k)!},
 \qquad 0\le k\le M.
\end{equation}
Write $u_1,\ldots,u_m$ for the relations of degree $L$ in $Y$ using
rays outside $Q$. For $1\le i\le m$ put
\[
 T_i=\operatorname{supp}u_i\setminus Q,\qquad
 \beta^{(i)}_j=(u_i)_{y_j}\quad(1\le j\le q).
\]
Set $b_i=\sum_{j=1}^q\beta^{(i)}_j$ and define
$W_i(k)$ by replacing $\beta^X$ by $\beta^{(i)}$ in \eqref{eq:isolated}.
Both factorial formulas define weights for all integers $k\ge0$,
although only $k\le M$ is isolated in \eqref{eq:isolated}. Write $W_i=W_i(0)$.

\begin{lem}\label{lem:joins}
Agreement through $L+q-1$ suffices for the following conclusions.
The $T_i$ are disjoint, their multiplicities are one, and
$\sum_{i=1}^m W_i=W_X$. Each $\beta^{(i)}$ has minimum zero and maximum at most
$M$. The unions of proper subsets of $Q$ and $T_i$ generate a subfan
$H_i$ complete in its span. Its rays are $H_i(1)=Q\cup T_i$.
Write $\operatorname{codim}H_i=n-\dim_\R\operatorname{span}H_i(1)$.
With $g^{(i)}=qM-b_i$, one has
\[
 |T_i|=g^{(i)}+h,\quad g^{(i)}\ge M,\quad
 \Delta_i:=\operatorname{codim}H_i=p-|T_i|=g-g^{(i)}=b_i-b.
\]
For $j\ne i$ one has $|T_j|\le\Delta_i+1$.
\end{lem}
\begin{proof}
For each ray $x$ outside $Q$, the cone expression for $-x$ has length
at least $L-1$. For $a\ge1$, the cone expression for $-ax$ is its
$a$-fold multiple and has minimum length among all expressions by
the Fano height inequality in Section~\ref{sec:relations}. Hence any
relation using $a$ copies of $x$ has length at least $aL$.
In particular each outside multiplicity at $L$ is one. Deleting $x$
from such a relation leaves the unique cone expression for $-x$,
which proves disjointness.

Subtracting $\ind_Q$ shows that $\min\beta^{(i)}=0$. With $a=\max\beta^{(i)}$ the
sum of $T_i$ has cone expression $a-\beta^{(i)}_j$ on $Q$, supported on
a proper subset. The set $T_i$ itself cannot generate a cone by
uniqueness, so $|T_i|\ge2$ and $qa-b_i<|T_i|$, giving $qa<L$.
This proves the weight and size formulas.

If a union of proper subsets failed to generate a cone, shorten it
inside $u_i+\ind_Q$. Some ray of $T_i$ survives, so the result must be $u_i$
by disjointness and the gap below $L+q$. Yet an omitted ray of $Q$
has higher multiplicity. Thus all these unions generate cones. A maximal
choice gives $q+|T_i|-2$ independent rays, and $\ind_Q,u_i$ are two independent
relations. To see completeness in the span, subtract from any real
expression the minimum coefficient on $T_i$ times $u_i$, then the new
minimum on $Q$ times $\ind_Q$. The result lies in a displayed cone. In
particular there are no other fan rays in this span. The codimension
formula follows from $n=p+q-2$.

For $j\ne i$ the projections of $T_j$ modulo the span of $H_i$ sum to
zero. No proper subset supports a nonzero nonnegative relation there.
Indeed its cone meets the span only at zero by the fan intersection
property. The projected kernel therefore has dimension one, since a
second direction would let us perturb the all-ones vector up to a first
zero coordinate. This proves $|T_j|\le\Delta_i+1$.
\end{proof}

If $\Delta_i=0$ the whole fan is $H_i$. Its nonnegative integral
relations are $\alpha\ind_Q+C u_i$ with $\alpha,C\in\NN$, as seen at
a zero of $\beta^{(i)}$ and at a member of $T_i$. Its series is
\eqref{eq:bundle} with shifts $\beta^{(i)}$. Thus the first $M$ ratios
recover the target shifts by Lemma~\ref{lem:log}. Matching the shifts
identifies the integral ray kernels, hence the lattices and fans, since
a maximal cone supplies a basis and the ray hull determines the fan.
If the shifts already agree, no ratios are needed.

\begin{proof}[Proof of Theorem~\ref{thm:recognition}\,(3)]
Here $\beta^X$ has one zero and $q-1$ copies of $M=A\ge2$.
By Lemma~\ref{lem:joins} every $W_i$ is at least $(M!)^{1-q}=W_X$.
Thus there is just one term, and equality forces the same list of shifts.
Its codimension is zero.
\end{proof}

\paragraph{Counting rays in maximal cones.}
Fix $H_i$ and let $\mathcal E$ be a finite family of relations $w$ with
pairwise disjoint nonempty exterior supports
$S(w)=\operatorname{supp}w\setminus H_i(1)$. Assume
\[
 w=\ind_{S(w)}+v(w),\qquad v(w)=w|_Q,\qquad
 \min_{1\le j\le q}v(w)_j=0 .
\]
Here $v(w)_j=w_{y_j}$. In this section and the next, $\sum_v$ sums
over $w\in\mathcal E$ with $v=v(w)$, retaining repetitions.
For each $1\le l\le q$ extend the cone omitting $y_l$ and a fixed member of $T_i$ to a maximal cone.
Its integral height form equals one on the generators, $1-q$ on $y_l$
and at most zero on any other omitted ray. The exterior sum for $v$
has height $qv_l-|v|$, requiring at least its positive part in generator
positions. Only $\Delta_i$ positions are available. Consequently
\begin{equation}\label{eq:capacity}
 \sum_v(qv_l-|v|)_+\le\Delta_i,\qquad
 \sum_v |v|\le q\Delta_i.
\end{equation}
Indeed the entries before taking positive parts sum to zero over $l$
and include $-|v|$. In particular $\sum_{j\ne i} b_j\le q\Delta_i$.

\begin{lem}\label{lem:outside}
Suppose $m=1$ and write $H=H_1$, $\Delta=\Delta_1$.
If $\Delta>0$, let $k$ be the first index with $W_X(k)\ne W_1(k)$.
It exists and $1\le k\le M$. The difference at $L+kq$ is supplied
by relations with pairwise disjoint exterior sets $S$ outside $H$,
each of multiplicity one. Their remaining entries $v$ lie on $Q$ and satisfy
\[
 \min_{1\le j\le q} v_j=0,\qquad v\le (M+k)\ind_Q,\qquad M+k+h\le |S|\le\Delta+1.
\]
In particular \eqref{eq:capacity} applies.
\end{lem}
\begin{proof}
Otherwise the ratios would give identical shifts and $\Delta=0$.
This is the first degree using exterior rays by \eqref{eq:isolated} and
positivity. Deleting an exterior ray again leaves the cone expression
of its negative. Thus the exterior sets are disjoint and all proper
subsets generate cones. The projection argument of Lemma~\ref{lem:joins}
gives the upper bound.

Write $w$ for one such relation and $w_H$ for its internal part. The
exterior sum has a strictly shorter cone expression $\gamma$ in $H$ by
completeness in the span and uniqueness of cone expressions. Thus
\[
 w_H+\gamma=\alpha\ind_Q+C u_1,\qquad \alpha q+CL<L+kq<2L .
\]
If $C=1$, then $\alpha\le k-1$ and the weight of $w$ is at least
$W_1(k-1)=W_X(k-1)\ge W_X(k)$, impossible as $H$ also contributes.
Thus $C=0$, $\alpha\le M+k$, and $w_H=v$ is supported on $Q$.
It has a zero by minimality of this exterior degree. Subtracting the
bound $|v|\le(q-1)(M+k)$ from $L+kq$ gives the lower bound on $|S|$.
\end{proof}

\begin{prop}\label{prop:scale}
Unless $X\simeq Y$, one has $p\ge2(M+h)-1$ and, for $M\ge2$,
\begin{equation}\label{eq:arith}
 1\le 3M^{-M}\left(\frac{M^M}{M!}\right)^{g/M-1}.
\end{equation}
\end{prop}
\begin{proof}
Choose $i$ maximizing $g^{(i)}$ and put $\Delta=\Delta_i$.
If $m>1$, Lemma~\ref{lem:joins} gives $\Delta\ge M+h-1$.
For $m=1$ the same follows from Lemma~\ref{lem:outside}.
Since $|T_i|\ge M+h$ this proves the bound on $p$.

Put $\delta=\Delta/M\ge1$. For $j\ne i$ we have
$b_j\ge\max(M,qM-\Delta)$ by $b_j\ge b_i\ge\Delta$ and projection.
Hence \eqref{eq:capacity} gives $m-1\le\delta(1+\delta)$, by considering
$q\le1+\delta$ and $q>1+\delta$ separately. Multiply the first
residual coefficient by $(M!)^q$. Each term is a product of $g^{(j)}$
factors at most $M$, including one full $M!$ because a shift is zero.
On the target side each falling product of length $a$ is at least
$(M!)^{a/M}$ by geometric means. Consequently
\[
 (M!)^{g/M}\le (1+\delta+\delta^2)M!\,M^{g-\Delta-M}.
\]
Rearrange and use that $(1+\delta+\delta^2)M^{-M\delta}$ decreases
for $\delta\ge1$ when $M\ge2$, by logarithmic differentiation.
\end{proof}

Since $g\le qM$ and $M!\ge(M/e)^M$, \eqref{eq:arith} proves the
logarithmic criterion of Theorem~\ref{thm:bundle}. For $q\le3$,
$A\ge2$ and $M\ge3$ it also proves recognition. Indeed $g\le3M-2$.
For $M=3,4$ use $(27/6)^{4/3}<9$ and $(256/24)^{3/2}<256/3$.
For $M\ge5$ use $(M!)^2>3M^M$, true at five with the ratio increasing
by a factor $(M+1)(M/(M+1))^M>1$.

\section{Pairwise sums at twice the residual degree}\label{sec:double}

We complete the finite tests of Theorem~\ref{thm:bundle}. The issue is
that several first relations may have the same combined weight as one
relation. Their pairwise sums, however, use disjoint sets off the fibre,
which makes their weights at $2L$ large.

\begin{proof}[Proof of Theorem~\ref{thm:recognition}\,(2)]
Here $M=1$. All first shifts are binary, so $W_X=W_i=1$ and $m=1$.
Write $\Delta=\Delta_1$. For $\Delta=0$ the binary lists already agree.
Otherwise Lemma~\ref{lem:outside} applies with $k=1$. For a correction
with internal part $v$ let $j_v,z_v$ count its twos and zeros on $Q$.
Its weight is $2^{-j_v}$, so
\[
 \sum_v 2^{-(j_v-b)}=1-2^{-\Delta}.
\]
In particular $j_v>b$. At a two, the height in \eqref{eq:capacity} is
$q-j_v+z_v\ge2$, forcing $\Delta\ge2$. Summing the contribution of
the twos over $Q$ gives
\[
 \sum_v j_v(q-j_v+z_v)\le q\Delta .
\]
Carrying repeated binary powers in pairs leaves $\Delta$ distinct
powers, so at least $\Delta$ terms occur. Some $j_v\ge2$ since the sum
of weights after rescaling is not a multiple of $1/2$.
Each summand in the inequality is at least $q$ and one is larger, since
$j(q-j+z)-q=(j-1)(q-j)+j(z-1)$ with $1\le j\le q-z$ and $z\ge1$.
This is impossible.
\end{proof}

\begin{lem}\label{lem:pairs}
Assume $M\ge2$ and agreement through $2L$. If $M=2$ or $A\le1$,
there is just one first residual relation in $Y$.
\end{lem}
\begin{proof}
Suppose $m\ge2$. Write $a,c,z$ for the numbers of twos, ones and
zeros in $\beta^X$, and $s_0=c+z=q-a$. Thus $W_X=2^{-a}$.
Set $w_i=W_i/W_X$, so $\sum_{i=1}^m w_i=1$. When $M=2$ let $a^{(i)}$ count the twos in $\beta^{(i)}$.
If $a>0$ then $M=2$ and $w_i=2^{a-a^{(i)}}$.
If $a=0$, each $w_i$ is the reciprocal of an even integer.
In either case the weights are $1/2$ or at most $1/4$.
For an index $i$ minimizing $b_i$, \eqref{eq:capacity} gives
$m-1\le q(b_i-b)/b_i\le q$, since $b_i>0$. If $a>0$ use
$b_i\le2q-2$ and $b\ge2a$ to obtain $m-1\le q(s_0-1)/(q-1)<s_0$.

For $Z\in\{X,Y\}$ define the normalized residual coefficient
\[
 \mathcal D_Z=2^q\cdot 12^a[t^{2L}](G_Z-J_q).
\]
The sums $u_i+u_j$ for $1\le i<j\le m$ are distinct by disjointness off $Q$.
The contribution of each pair to $\mathcal D_Y$ is at least
\begin{equation}\label{eq:pair}
 2 w_i^2 w_j^2
 \begin{cases}
  4/3,& w_i=1/2,\\
  16/9,& w_i\le1/4 .
 \end{cases}
\end{equation}
To verify this, put $R(x,y)=(x+y)!/(x!y!)^2$ for $x,y\in\NN$.
The weight before normalization is
$W_i^2W_j^2/\prod_{l=1}^q R(\beta^{(i)}_l,\beta^{(j)}_l)$.
The factor $R$ is at most two, at most one if $x=0$, at most $3/2$
if $x\ge2$, and at most $9/8$ if $x\ge3$. Indeed for $x\ge y$ the
ratio $R(x+1,y)/R(x,y)=(x+y+1)/(x+1)^2$ is at most one, and the
diagonal decreases from $x=1$ onwards. It suffices by symmetry to check
the pairs up to maximum three. Reserve one zero of $\beta^{(i)}$.
If $M=2$ use the factor $4/3$ gained at each of its $a^{(i)}$ twos.
If $M>2$ then $a=0$, and $w_i\le1/4$ requires two entries at least
two or one entry at least three. This proves \eqref{eq:pair}.

When some $w_i=1/2$, put it first in each of its pairs and sum using
$\sum_{j\ne i}w_j^2\ge1/(4(m-1))$. Otherwise
$\sum_{i<j}w_iw_j\ge3/8$. Cauchy--Schwarz in \eqref{eq:pair} gives
the following respective lower bounds for $\mathcal D_Y$:
\[
 \frac{1}{6(m-1)}\qquad\text{or}\qquad\frac{1}{m(m-1)} .
\]
In $X$ the term with two base units has weight $2^{-L}6^{-a}$.
The only other residual term occurs if $q\mid L$, with one base unit
and $L/q$ fibre units. We compare the normalized values.

\begin{itemize}
\item If $a>0$, then $s_0\ge m\ge2$. The normalized residual is
$2^{-s_0-h}$, plus $3^{-q}(3/5)^a4^{-c}$ only if $h=q$.
In the latter case it is at most $2^{-2s_0-1}+3^{-s_0-1}<2^{-s_0-1}$.
But $2^{-s_0-1}$ is strictly less than both lower bounds with $m=s_0$,
by checking $s_0=2,3$ and then doubling the denominators on the left.
\item If $a=0$ and $M\ge3$, the normalized residual is at most
$2^{-2q-1}+12^{-q}$ since $L\ge3q+1$ and any integral $L/q$ is at
least four. This is less than both bounds with $m=q+1$, starting at
$q=2$ and decreasing by at least a factor of four per step.
\item If $a=0$ and $M=2$, the upper bound is $2^{-q-1}$ for $h<q$ and
$2^{-2q}+3^{-q}$ for $h=q$. Both are below the two lower bounds
with $m=q+1$ for $q\ge4$, by comparison at four and geometric decay.
For $q=3$ each weight is at least $1/4$. Thus a half forces $m\le3$,
and either lower bound in its applicable case is at least $1/12$,
larger than both upper bounds.
For $q=2$ the weights must be two halves. Thus $|T_i|=L-2$ for each,
and Lemma~\ref{lem:joins} gives $2(L-2)\le p+1\le L+1$.
Hence $L=5$. The pair contributes at least $1/24$ before normalization,
greater than $2^{-5}$.
\end{itemize}
All cases contradict agreement.
\end{proof}

\begin{proof}[Completion of the finite assertions of Theorem~\ref{thm:bundle}]
It remains to consider the hypotheses of Lemma~\ref{lem:pairs}.
Again let $a,c,z$ count the twos, ones and zeros of $\beta^X$.
If $M=2$, equality of first weights gives the same number $a$ of twos.
If $M>2$ and $A\le1$, both lists are binary since $W_1=W_X=1$.
Suppose $\Delta=\Delta_1>0$. In both cases $\beta^{(1)}$ has $\Delta$
more ones than $\beta^X$, so $\Delta\le z-1$. The first discrepancy
of Lemma~\ref{lem:outside} occurs at $L+q$, since
$W_1(1)/W_X(1)=2^{-\Delta}$. Each exterior correction satisfies
\[
 |v|\ge L+q-\Delta-1\ge 3q-\Delta \ge q .
\]
There are at most $\Delta$ such corrections by \eqref{eq:capacity}.
If $M=2$, multiply by $6^q$. The target becomes $6^z3^c$.
Each correction contributes at most $3^\Delta$, since it is a product
of $\sum_{l=1}^q(3-v_l)=|S|-h\le\Delta$ factors at most three.
But $(z-1)3^{z-1}<6^z/2$. If $M>2$ then $b=c$ and
$|v|\ge2q+1+b$. Since $v$ has a zero, its weight is at most
$2^{q-1-|v|}\le2^{-q-2-b}$ by $j!\ge2^{j-1}$ for $j\ge1$.
Again the total is less than half the target $2^{-b}$.
Thus $\Delta=0$ and the lists agree.
\end{proof}

\begin{ex}\label{ex:twos}
Take $p=8$, $q=7$ and twists $(0,0,0,1,2,2,2)$.
Then $L=15$, $M=2$, $h=1$ and $(a,c,z)=(3,1,3)$ in the notation of
Lemma~\ref{lem:pairs}. The residual weight $1/8$ at degree $15$
could arithmetically split into two terms of $1/16$.
But $s_0=4$ forces $m\le4$ if there is a split, so the normalized
residual at degree $30$ would be at least $1/18$.
The actual value is $2^{-5}=1/32$.
\end{ex}

\section{A dimension bound for possible exceptions}\label{sec:asym}

We prove the quantitative assertion of Theorem~\ref{thm:bundle}.
Assume $M\ge3$ and equal dimensions. First we bound $g$ by comparing
integer products. We then bound $q$ in terms of $g$ by recovering a
polynomial from the period.

Write $(x)_a=\prod_{j=0}^{a-1}(x-j)$ for $a\in\NN$ and
$\eta_\ell=(\ell!)^{1/\ell}$ for positive integers $\ell$. For $\ell\ge3$ one has
$\eta_\ell>\sqrt \ell$ by pairing $j$ with $\ell+1-j$ in $(\ell!)^2$.
For each $k\ge0$ put $\ell=M+k$ and define
\[
 D_X(k)=(\ell!)^q W_X(k)=\prod_{j=1}^q(\ell)_{M-\beta^X_j}.
\]
Use the analogous definition for $D_i(k)$. These are products of
$g$ and $g^{(i)}$ integers, respectively, each at most $\ell$.
In particular $D_X(k)\ge\eta_\ell^g$ by geometric means.

\begin{lem}\label{lem:largeg}
If $X\not\simeq Y$ and their periods agree through $L+Mq$, then
with an absolute implied constant we have
\[
 \log g=O\left(\frac{M\log\log(3M)}{\log(2M)}\right).
\]
\end{lem}
\begin{proof}
Let $s_\pi=\#\{a\le2M:a\text{ prime}\}$ and put
\[
 \mathfrak C(M)=1.4\cdot30^{s_\pi+3}s_\pi^{4.5}(\log(2M))^{s_\pi}.
\]
If $U,V$ are unequal products of at most $g$ integers from $1$ to $2M$,
then
\begin{equation}\label{eq:matveev}
 |U/V-1|>\exp\{-\mathfrak C(M)(1+2\log g)\}.
\end{equation}
We use Matveev's estimate in the multiplicative form of Bugeaud,
Mignotte and Siksek \cite[Theorem 9.4, p.~16]{BMS}. Take the real
field $\Q$ and the $s_\pi$ primes up to $2M$ as bases. The exponents are
differences of valuations and have absolute value at most
$g\log_2(2M)\le g^2$, since $g\ge M\ge3$.
The logarithm of each prime is an admissible height parameter.
We have
\[
 \log \mathfrak C(M)=O\left(\frac{M\log\log(3M)}{\log(2M)}\right).
\]
Indeed $s_\pi=O(M/\log(2M))$. For integers $t\ge2$, all primes in $(t,2t]$
divide $\binom{2t}{t}\le4^t$, giving at most $t\log4/\log t$ such primes.
For $M\ge16$ sum over dyadic intervals from the power of two just below
$\sqrt M$ up to the power of two above $2M$, and count smaller primes
trivially. The finitely many smaller $M$ affect only the constant.

Suppose $X\not\simeq Y$ and choose $i$ maximizing $g^{(i)}$. Every $j\ne i$
has $g^{(j)}\le\min(g^{(i)},g-g^{(i)})\le g/2$ by projection.
If there is more than one first relation, the count in the proof of
Proposition~\ref{prop:scale} gives
\[
 0<1-D_i(0)/D_X(0)\le(g+g^2)(\sqrt M/\eta_M)^g.
\]
Here we used the equality of the residual coefficients, with $J_q$
removed even if $h=q$. If there is just one first relation, $D_i(0)=D_X(0)$, which implies
$\eta_M^g\le M^{g^{(i)}}$ and $\Delta_i\le g/2$.
In this latter case take the first mismatch $1\le k\le M$ from Lemma~\ref{lem:outside}.
After multiplication by $(\ell!)^q$, each correction contributes a product
of $|S|-h\le\Delta_i$ factors at most $\ell$. Also
$|v|=q\ell-(|S|-h)\ge qk$ since $\Delta_i\le qM$.
By \eqref{eq:capacity} there are at most $\Delta_i/k$ corrections.
Hence
\[
 0<1-D_i(k)/D_X(k)\le g(\sqrt \ell/\eta_\ell)^g.
\]
In either case the upper bound has the form
$(g+g^2)\theta^g$ for an absolute $\theta<1$. Indeed
$\eta_\ell>\sqrt \ell$ for $\ell\ge3$ and $\eta_\ell\ge \ell/e$ by integration of
$\log x$, so $\sup_{\ell\ge3}\sqrt \ell/\eta_\ell<1$.
Comparison with \eqref{eq:matveev} gives
$g=O((1+\mathfrak C(M))(1+\log g))$, whence $g=O((1+\mathfrak C(M))^2)$.
This proves the lemma.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:bundle}]
Assume $X\not\simeq Y$ and agreement through $2n^2$.
As $L\le p+(q-1)(p-1)\le pq\le n^2$, all preceding tests apply.
In particular $g\ge2M+h-1$ by Proposition~\ref{prop:scale}, so $p\le2g$.
Put
\[
 K=\left\lceil\frac{2g\log(2g)}{\log(3/e)}\right\rceil .
\]
We will exclude $q>8(K+1)(g+1)$. This suffices since the complementary
inequality gives $n=O(g^2\log(2g))$ and Lemma~\ref{lem:largeg}
then bounds $\log(n+1)$.

\paragraph{Bounded supports outside the fibre.}
Assume $q>8(K+1)(g+1)$. Then $2K(q+1)\le2n^2$.
For $0\le k\le g$, set $\ell=M+k$ and sample degree $\ell q+h$.
This is within the prefix since $\ell\le2g$. The only term of
\eqref{eq:bundle} is $(u,v)=(1,k)$. Indeed $u\le \ell/M$ and
$uh\equiv h\pmod q$, with $uh\le2g^2<q$. After multiplication by $(\ell!)^q$ the target is the value at $\ell$ of
the monic polynomial
\[
 P_{\rm fall}(x)=\prod_{j=1}^q (x)_{M-\beta_j^X},\qquad \deg P_{\rm fall}=g.
\]

In a relation of $Y$ at this degree denote the part on $Q$ by $w$ and
the part off $Q$ by $Z$. Thus $Z!=\prod_{x\in\mathcal R_Y\setminus Q}Z_x!$.
Here \emph{exterior} means outside $Q$. The ray bound in Lemma~\ref{lem:joins}
gives $w_j\le \ell$ using the shortest degree $q$ for fibre rays, and all
exterior multiplicities are at most $B=\lfloor \ell/M\rfloor<\ell$.
Set $\gamma_j=\ell-w_j$. The normalized contribution satisfies
\[
 \ell^g\ \ge\ P_{\rm fall}(\ell)\ \ge\ \frac{\prod_{j=1}^q(\ell)_{\gamma_j}}{Z!}
 \ \ge\ \eta_\ell^{|Z|-h}\eta_B^{-|Z|}.
\]
The last step uses $\sum\gamma_j=|Z|-h$ and the monotonicity of
$\eta_B$. Since $\eta_\ell\ge \ell/e$ and $\eta_B\le B\le \ell/3$, we obtain
$(3/e)^{|Z|}\le \ell^{g+h}\le(2g)^{2g}$. Thus $|Z|\le K$.
In particular $\gamma$ has a zero and is the cone expression on $Q$
of the sum of $Z$.

\paragraph{Shortening with boundedly many fibre rays.}
For any nonempty exterior multiset $Z$ of size at most $2K$ whose sum lies
in the span of $Q$, write $\gamma$ for its cone expression on $Q$.
Such an expression exists since the proper subsets of $Q$ give the
complete simplex fan in that span. Put $\delta(Z)=|Z|-|\gamma|>0$,
by strict shortening. We have $\delta(Z)\ge h$.
Indeed with $a=\max\gamma_j$ there is a relation with entries
$a-\gamma_j$ on $Q$ of total length $qa+\delta(Z)$. It is at most
$2K(q+1)$, so prefix agreement gives $qa+\delta(Z)=uL+vq$
with $u,v\in\NN$. As $u\le2K+1$, both $\delta(Z)$ and $uh$ are
below $q$. Their congruence gives $\delta(Z)=uh\ge h$.

Every sampled $Z$ has $\delta(Z)=h$. We claim that each proper
submultiset $U$ of $Z$, together with any multiset $R$ of at most $K$
rays on $Q$, is supported on a cone. Otherwise shorten $U+R$ to a cone
expression with exterior part $E$ and internal part $F$.
The nonempty exterior multiset $Z'=Z-U+E$ has sum represented on $Q$
by $\gamma+R-F$. Here $|Z'|\le2K$ and the signed
expression has at most $4K$ nonzero entries. If it has a negative
entry, normalizing by adding a multiple of $\ind_Q$ gives length at least
$q-|F|\ge q-2K>2K$, contrary
to $|\gamma'|<|Z'|$ for the cone expression $\gamma'$.
Thus $\gamma'=\gamma+R-F$, and
\[
 \delta(Z')=h-|U|-|R|+|E|+|F|<h ,
\]
a contradiction.

The entire support of $Z$ cannot lie on a cone, since its positive
sum would lie both there and in the span of $Q$. Thus $Z$ is a set
$S$, since otherwise one copy of each ray would be a proper submultiset.
All proper subsets generate cones meeting the span of $Q$ trivially.
The projection argument of Lemma~\ref{lem:joins} gives $|S|\le p$.

\paragraph{Polynomial comparison.}
Let $\mathcal S_k$ be the collection of exterior supports at degree
$(M+k)q+h$ in $Y$. Put $\mathcal S=\bigcup_{k=0}^g\mathcal S_k$,
so each support occurs just once. For $S\in\mathcal S$ its cone expression $\gamma_S$ is independent of the sample. A lift
exists at $\ell$ precisely when $\max\gamma_S\le \ell$, with fibre entries
$\ell-\gamma_{S,j}$. For smaller $\ell$ the falling product vanishes.
Consequently
\[
 P_{\rm fall}(x)=\sum_{S\in\mathcal S}\prod_{j=1}^q (x)_{\gamma_{S,j}}
\]
holds at $x=M,\ldots,M+g$ and hence identically, since each term has
degree $|S|-h\le g$. Some $S$ must have size $p$.

Take $T=T_i$ from any first relation. If $S,T$ are distinct and meet,
cancel their common rays in the equality of sums
$\mathcal V_Y(\ind_S+\gamma_T)=\mathcal V_Y(\ind_T+\gamma_S)$. Both remainders are cone expressions by the
claim about proper subsets and bounded fibre multisets. Their different
exterior parts contradict uniqueness. If disjoint, project $S$ modulo
the span of $H_i$. Again no proper subset has a positive dependence
there, so $p-1\le\Delta_i=p-|T|$, impossible since $|T|\ge2$.
Thus $S=T$, giving $\Delta_i=0$ and the desired contradiction.
For equality of full periods, dimension is recovered in Section~\ref{sec:problem}.
At fixed $M$ the dimension bound leaves only finitely many pairs $(p,q)$.
\end{proof}

\section{Excluding unbounded residual parameters}\label{sec:large}

We show that the parameter $M$ itself is bounded in every possible
exception to rank-two recognition. A large first coefficient forces
one relation to account for almost all its weight. We will propagate
this estimate through $M$ further coefficients and then recover integer
multiplicities from approximate logarithmic data.

\begin{prop}\label{prop:large}
There is an absolute $M_0$ such that if $M\ge M_0$, agreement through
$L+Mq$ between a rank-two target and any competitor of the same
dimension implies isomorphism.
\end{prop}

\begin{proof}
Suppose otherwise and take a sequence of nonisomorphic pairs with
$M\to\infty$. Use the notation of Sections~\ref{sec:recognition}
and~\ref{sec:asym}, in particular the normalized weights $D_X(k)$
and $D_i(k)$. Fix $i$ with $g^{(i)}$ largest and write
$H=H_i$, $\Delta=g-g^{(i)}$. We know $\Delta\ge M+h-1$ by the proof
of Proposition~\ref{prop:scale}. In particular $g\to\infty$.

\paragraph{A dominant relation and a large fibre.}
By the count in Proposition~\ref{prop:scale},
\[
 (M/e)^g\le D_X(0)=\sum_{j=1}^m D_j(0)
   \le (1+g+g^2)M^{g-\Delta}.
\]
Thus $\Delta\log M\le(1+o(1))g$, giving $\Delta=o(g)$
and $g/M\to\infty$.
We claim that $q>g/160$ eventually.
If $m>1$ put $k_0=0$. Otherwise take the first discrepancy $k_0$
of Lemma~\ref{lem:outside}. The two estimates for the missing weight
in the proof of Lemma~\ref{lem:largeg}, before division by $D_X(k_0)$,
give
\[
 0<D_X(k_0)-D_i(k_0)\le (g+g^2)(2M)^\Delta
                 \le \exp((1+o(1))g).
\]
Each of the two integers is a product of $q$ falling factorials of
combined length at least $g^{(i)}$. Split each falling factorial into
blocks of sixteen consecutive factors and a remainder. Each complete
block is divisible by $16!$, by integrality of binomial coefficients.
If $q\le g/160$, the logarithm of the positive difference is at least
\[
 (g^{(i)}/16-q)\log(16!)\ge(0.9-o(1))g\,\log(16!)/16,
\]
a contradiction since $16!\ge(16/e)^{16}$. Hence $\Delta=o(q)$.

\paragraph{All exterior supports are small.}
Take any relation at $d=L+kq$, $0\le k\le M$, using rays outside $H$.
Their multiplicities are one since $d<2L$. Let $S$ be their set.
Project modulo the span of $H$. The projected vectors sum to zero, so
a subset of at most $\Delta+1$ admits a positive dependence. Indeed
a minimal convex combination giving zero uses affinely independent
vectors. This subset cannot generate a cone. Such a cone would meet
the span of $H$ only at zero by completeness of $H$ in its span,
and its generators would be independent.
If the subset were proper in $S$, shortening it would leave an exterior
ray and lower the degree by at most $\Delta+1<q$. This contradicts
the spacing of the residual degrees in \eqref{eq:isolated}. Hence
\[
 |S|\le\Delta+1.
\]
The same shortening argument shows that every proper subset generates
a cone.

Write $w$ for the part in $H$ and $\gamma$ for the cone expression of
the sum of $S$ in $H$. As in Lemma~\ref{lem:outside},
\[
 w+\gamma=\alpha\ind_Q+C u_i,\qquad
 \alpha q+CL<d,\qquad C\in\{0,1\}.
\]
Here $\alpha,C$ are nonnegative integers because $H$ has exactly the
two indicated relation generators.
We prove for all $k$ that
\begin{equation}\label{eq:tiny}
 0\le 1-D_i(k)/D_X(k)\le
 \varepsilon:=2g(2M)^\Delta(e/M)^g.
\end{equation}
In particular $\log\varepsilon\le-(1-o(1))g\log M$.

Proceed by induction starting at $k=0$. If $C=1$, then $k\ge1$
and $\alpha\le k-1$. The weight is at least $W_i(k-1)$ by the
coordinatewise bound on $w$. By induction this exceeds
$W_X(k-1)/2$. The ratio $W_X(k-1)/W_X(k)=\prod_{j=1}^q(k+\beta^X_j)$
is at least $M+1$ if some $\beta^X_j=M$. In general it is at least
two unless $k=1$ and all shifts are zero. This last case is impossible
here since then $g=qM$, contradicting $q>g/160$ for large $M$.
Thus $C=1$ is impossible.

Consequently $w$ is supported on $Q$, and $w\le \ell\ind_Q$ for $\ell=M+k$.
In fact $\alpha=\ell$ since
$0\le|\gamma|=|S|-h-q(\ell-\alpha)\le\Delta-q(\ell-\alpha)$ and $\Delta<q$.
The contribution after multiplication by $(\ell!)^q$ is a product of
$|S|-h\le\Delta$ factors at most $\ell$.

\paragraph{Counting all remaining contributions.}
For each such set $S$ we have $w=\ell\ind_Q-\gamma_S$, with
$\gamma_S$ the cone expression of the sum of $S$ on $Q$ and
$|\gamma_S|=|S|-h\le\Delta$. Thus $S$ determines $w$.
Suppose two distinct sets $S,S'$ at this step meet. Cancel the common terms from the two multisets in
\[
 \mathcal V_Y(\ind_S+\gamma_{S'})=\mathcal V_Y(\ind_{S'}+\gamma_S).
\]
The first remainder is $S\setminus S'$ together with the coordinatewise
positive part of $\gamma_{S'}-\gamma_S$. It is contained in the original
relation on $S$ since $\gamma_{S'}\le \ell\ind_Q$. Its length is at most
$2\Delta<q$. Shortening it would leave a shared exterior ray and
contradict the gap below $d$. Thus both remainders are cone expressions,
contrary to uniqueness. This proves disjointness.
Apply \eqref{eq:capacity} after removing the minimum fibre multiplicity
from each relation by subtraction of copies of $\ind_Q$. The remaining fibre
mass is $q\max_j\gamma_{S,j}-|\gamma_S|\ge qM-\Delta$, since the
reduced degree is at least $L$. Hence there are at most
$q\Delta/(qM-\Delta)\le 2g$ terms. Dividing their total normalized
weight by $D_X(k)\ge(M/e)^g$ proves \eqref{eq:tiny} and completes
the induction.

\paragraph{Recovering the multiplicities.}
For $0\le j\le M$ let $\delta_j$ be the number of shifts equal to $j$
in $\beta^{(i)}$ minus the number in $\beta^X$. Write $\tau_j=\sum_{u=j}^M\delta_u$ for $1\le j\le M$. Since $\sum_{j=0}^M\delta_j=0$,
summation by parts gives, for the matrix $B=(B_{kj})_{k,j=1}^M$,
\[
 \sum_{u=0}^M\delta_u\log(k+u)=
 \sum_{j=1}^M \tau_j B_{kj},\qquad
 B_{kj}=\log\frac{k+j}{k+j-1}\quad(1\le k,j\le M).
\]
By taking consecutive ratios in \eqref{eq:tiny} the left side has
absolute value at most $4\varepsilon$.

We can test these small errors against the integer vector $\tau=(\tau_1,\ldots,\tau_M)^{\mathsf T}$ itself.
Put $P_\tau(x)=\sum_{j=1}^M \tau_jx^{j-1}$. Integrating
$x^{k+j-2+u}$ first in $u\in[0,1]$ and then in $x\in[0,1]$ gives
\[
 \tau^{\mathsf T}B\tau
 =\int_0^1 P_\tau(x)^2\int_0^1x^u\,du\,dx
 \ge\int_0^1 xP_\tau(x)^2\,dx .
\]
If $\tau\ne0$, the last integral is positive and its product by $(2M)!$
is an integer by termwise integration. On the other hand $|\tau_j|\le g$,
since each list has at most $g$ entries below $j$. We would obtain
\[
 1\le (2M)!\,4Mg\varepsilon=o(1),
\]
as $g/M\to\infty$. Thus all the tails vanish eventually. The shifts
agree, contradicting $\Delta>0$.
\end{proof}

\section{The optimal cutoff against arbitrary ranks}\label{sec:optimal}

We prove Theorem~\ref{thm:optimal}. Put $C_n=1+\lfloor(n+1)^2/4\rfloor$.
For a rank-two target we have the first bound below.
When $L>q$ the parameters in \eqref{eq:scale} also give the second.
\begin{equation}\label{eq:target}
 L\le q(p-1)+1\le C_n,\qquad
 L+(g-M)q=q(p-h)+h\le C_n .
\end{equation}
The first inequality uses $A\le p-1$, and substitution of $L=qM+h$
and $g=p-h$ gives the identity. The product bound uses
$q+p-1=n+1$. We first treat small $g$, where there may be too few
coefficients for Proposition~\ref{prop:large}.

\begin{lem}\label{lem:smallg}
Suppose $L>q$ and $g<2M$. Agreement through $C_n$ with any competitor
of dimension $n$ implies isomorphism.
\end{lem}
\begin{proof}
Agreement through $L$ gives a unique shortest support $Q$ in $Y$,
as $q<L$. Consider first $L=q(p-1)+1$. The shift sum is $(q-1)(p-1)$,
so the target shifts are $p-1$ except at a single zero.
In $Y$ take any first residual relation with outside set $T$
and fibre entries $\beta$. The argument at the start of
Lemma~\ref{lem:joins} only uses agreement through $L$ to show that
the outside entries are one, $\min\beta=0$ and $\max\beta\le p-1$.
Every proper subset of $T$ generates a cone, since shortening leaves
an outside ray. Projecting modulo the span of $Q$ as in that lemma
gives $|T|\le p$. Thus
\[
 L=|T|+\textstyle\sum_{j=1}^q\beta_j\le p+(q-1)(p-1)=L .
\]
Both bounds are equalities. Write $z$ for the unique fibre ray with
zero shift. Then $\sum_{x\in T}x=(p-1)z$.

Every proper subset of $T$ together with a proper subset $V$ of $Q$
generates a cone. If $z\notin V$, delete an omitted member of $T$
from the first relation and use the cone expression of its negative.
If $z\in V$, the sum of all of $T$ and $V$ has cone expression
$(p-1)z+\sum_{v\in V}v$, saving exactly one in length.
Any shortening of the proposed subset would attain this minimum while
retaining an omitted member of $T$, violating uniqueness.
These cones therefore give the complete rank-two fan by the argument
of Lemma~\ref{lem:joins}.

Now $L<q(p-1)+1$. Since $g\ge M$, we have $h\le p-M$.
Hence either $M=p-2$ and $h\le2$, or $M\le p-3$.
In both cases $L+q-1\le C_n$. Apply Lemma~\ref{lem:joins}.
For any $i$, $\Delta_i\le g-M<M$, so the bound
$|T_j|\le\Delta_i+1$ precludes a second relation.
Remove one zero from each of the two shift lists. Their remaining
deficits from $M$ sum to $g-M$ and $g^{(i)}-M$, respectively.
All surviving shifts thus lie in $[M-(g-M),M]$.
By Lemma~\ref{lem:log} at most $g-M$ ratios suffice to distinguish
different lists, and \eqref{eq:target} covers all of them.
If $\Delta_i>0$, at the first mismatch $1\le k\le g-M$ the proof of
Lemma~\ref{lem:outside} uses only terms through that mismatch and gives
$M+k+h\le\Delta_i+1$, impossible. Thus $H_i$ is full dimensional,
and the ratios give identical lists.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{thm:optimal}]
Suppose there are nonisomorphic pairs agreeing through $C_n$ in
unbounded dimensions, and pass to a sequence with $n\to\infty$.
Equal factors are covered by Theorem~\ref{thm:recognition}\,(1)
since $2q-1\le C_n$ for $n=2q-2$ and $q\ge3$.
By Lemma~\ref{lem:smallg} we can assume $g\ge2M$. Now $L+Mq\le C_n$,
so Proposition~\ref{prop:large} bounds $M$. In particular $L=O(n)$,
and the prefix eventually includes $2L$.
Theorem~\ref{thm:bundle} excludes $M\le2$.
Lemma~\ref{lem:largeg} bounds $g$, and
Proposition~\ref{prop:scale} gives $h\le g$. Therefore $p$ and the
integer $K$ of Section~\ref{sec:asym} are bounded while $q\to\infty$.
The final argument of that section needs only $q>8(K+1)(g+1)$
and agreement through $2K(q+1)$. Both hold eventually, a contradiction.

For equality of the full periods, dimension is recovered as in
Section~\ref{sec:problem}. Only finitely many dimensions remain, each
with finitely many isomorphism classes by \cite[Section 1 and Theorem 5.2]{Obro}.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{thm:optimal}]
Take $n\ge3$, $q=\lfloor(n+1)/2\rfloor$ and $p=n+2-q$.
Use the bundle with a single positive twist $p-2$.
Write $T$ for its $p$ base rays and $Q$ for its $q$ fibre rays,
so $\mathcal V_X(\ind_Q)=0$ and $\mathcal V_X(\ind_T)=(p-2)z$ for $z\in Q$.
By Lemma~\ref{lem:joins} applied to the bundle itself, the maximal
cones omit one member of each block. Fix $x\in T$ and subdivide at the new ray $y=x+z$.
Every maximal cone containing $x,z$ is replaced by two cones,
adjoining $y$ and dropping $x$ or $z$ respectively. This subdivides
the original cone along the two regions determined by the ordering
of the $x,z$ coordinates. Each new cone is unimodular.

We check ampleness by the facet heights of Section~\ref{sec:relations}.
For an unchanged cone omitting $z$, its height at $z$ is $1-q$,
and for one containing $z$ but omitting $x$, its height at $x$ is $-1$.
Hence $y$ has height at most zero in either case. In a new cone,
the dropped ray has height zero. The two originally omitted rays of
$T,Q$ have heights $0,1-q$ when dropping $x$, and $1-p,2-q$
when dropping $z$, by the two sum relations. Thus the new complete
smooth fan defines a projective Fano variety $Y$. It has rank three.

In a nonnegative relation replace each of the $a$ copies of $y$
by $x+z$. This gives a relation of the original bundle with parameters
$u,v$ in \eqref{eq:bundle}, where $x,z$ have multiplicities $u,v$.
Conversely any $0\le a\le\min(u,v)$ is possible. The new degree is
$Lu+qv-a$. The old terms correspond to $a=0$. The least degree with
$a>0$ occurs at $u=v=a=1$, and its weight is positive. It is
\[
 L+q-1=q(p-1)+1=C_n ,
\]
as $L=q(p-2)+2$. This proves the lower bound.
\end{proof}

\paragraph{An effective range.}
Here we make the finite reduction explicit. The constants are deliberately
loose. Put
\[
 U=2^{1600},\qquad
 V_*=\bigl(100(1+(60U)^{4U})\bigr)^2,\qquad n_0=4096V_*^3 .
\]
Then equality in Theorem~\ref{thm:optimal} holds for every $n\ge n_0$.
Suppose $X\not\simeq Y$ have the same dimension, $X$ has rank two,
$L>q$, $M\ge U$ and their periods agree through $L+Mq$.
Take $i$ maximizing $g^{(i)}$ and put $\Delta=g-g^{(i)}$.
As in the proof of Proposition~\ref{prop:large}, $k_0=0$ for $m>1$ and otherwise $k_0$ is the first mismatch,
and $\varepsilon=2g(2M)^\Delta(e/M)^g$.
Then $\log M>1024$ and $g\ge M$. The estimates
in Proposition~\ref{prop:large} give
\[
 \log(1+g+g^2)\le g/100,\quad
 \Delta\log M\le1.01g,\quad \Delta<g/1000 .
\]
The missing weight at $k_0$ has logarithm at most $1.03g$, whereas
the block lower bound for $q\le g/160$ exceeds $1.5g$.
Thus $2\Delta<q$. Further, $g\ge1000M$ by $\Delta\ge M$,
and $\log\varepsilon\le-0.99g\log M$. This is less than
$-\log(4Mg(2M)!)$, using $(2M)!\le(2M)^{2M}$. The proof therefore
excludes every $M\ge U$ under its stated prefix hypothesis.

Now suppose $n\ge n_0$ and $M<U$. The prefix through $C_n$
contains $2L$ since $L\le q(M+1)\le nU$. As in the upper bound,
we need only consider $M\ge3$ and $g\ge2M$.
In Lemma~\ref{lem:largeg} one may take $\theta=e^{-1/32}$.
Indeed $(\ell!)^2\ge \ell^\ell(32/31)^{2\ell}$ for $3\le \ell\le8$ by substitution,
and $\sqrt \ell/e\ge3/e>e^{1/32}$ for $\ell\ge9$. Since $s_\pi\le2U$
in \eqref{eq:matveev}, we have $\mathfrak C(M)\le(60U)^{4U}$ by its displayed
formula. The comparison in that lemma yields
\[
 g/32\le(1+\mathfrak C(M))(1+2\log g)\le 3(1+\mathfrak C(M))\sqrt g,
 \qquad g\le V_* .
\]
Consequently $p\le2V_*$ and $K\le64V_*^2+1$ by $\log(2g)\le g$.
Now $q\ge n-2V_*>8(K+1)(g+1)$ and $2K(q+1)\le C_n$,
as required. Thus the injectivity test for rank-two targets against arbitrary competitors
reduces to finitely many explicit dimensions. Theorem~\ref{thm:finite}
and enumeration in each dimension give a decision procedure, though
this estimate is far too large for exhaustive computation.

\section{Reconstruction for generalized Bott manifolds}\label{sec:towers}

We recover the tower from the last block to the first. A later block
can carry several different multiplicities. Two consecutive samples
suffice for such a list when the twists into the block are already known.
When they are unknown, we use the logarithmic interpolation of Section~\ref{sec:two}.

\paragraph{The series.}
The fan \eqref{eq:fan} is the one in Suyama \cite[Section 2]{Suyama}.
The vector for $(j,i)$ there has first entry $a_{ij}$, with the remaining
entries given by $b_{ik}$ if $j=i+1$ and zero otherwise. This gives a
smooth projective toric variety of rank $r$. The minimum of zero and
the entries of any twist vector is zero, so the recursion of
\cite[Theorem 1(1)]{Suyama} leaves the vectors unchanged, and the
function $\nu$ there sums their entries. Hence \eqref{eq:conditions}
gives exactly the Fano inequalities for these twists. We include two-block
towers with $A_1\ge1$ in the argument, using the same definitions.
They give all nonproduct bundles of Section~\ref{sec:two}, after choosing
a largest twist as first coordinate.

Let $m_j$ be the multiplicity of $v_j^0$ and $u_j$ that of $e_{j1}$.
Use row vectors $u=(u_1,\ldots,u_r)$ and $m=(m_1,\ldots,m_r)$.
Set $m_0=0$, $b_{0,k}=0$ for $k\in\mathcal J_1$, and let $I$ denote
the $r\times r$ identity. Balancing first coordinates gives
\[
 u=m(I-A),\quad P=(p_{ij})=(I-A)^{-1}=I+A+\cdots+A^{r-1},\quad m=uP.
\]
For $k\in \mathcal J_j$ the other multiplicities, including $m_j$ at $k=0$,
are $m_j-b_{j-1,k}m_{j-1}$, with the subtracted term zero at $j=1$.
These are nonnegative for any $u\in\NN^r$ since $m_j\ge A_{j-1}m_{j-1}$
for $j>1$. Writing $f_j=d_j-R_j$, we obtain
\begin{equation}\label{eq:series}
 G_X(t)=\sum_{u\in\NN^r}
 \frac{t^{\sum_{j=1}^r h_j u_j}}{\displaystyle
 \prod_{j=1}^r\left(u_j!\prod_{k\in \mathcal J_j}(m_j-b_{j-1,k}m_{j-1})!\right)},
 \qquad h_i=1+\sum_{j=i}^rp_{ij}f_j .
\end{equation}
Indeed the length is $\sum_{j=1}^r(u_j+f_jm_j)$.
By $P=I+AP$ and the row bound,
\begin{equation}\label{eq:degrees}
 h_i=1+f_i+\sum_{j>i}a_{ij}(h_j-1),\qquad
 A_i h_{i+1}<h_i\le1+f_i h_{i+1}\le H_i\quad(i<r).
\end{equation}
After reserving one unit of $a_{i,i+1}$, each remaining unit in column
$j$ of row $i$ gives
$h_i-h_{i+1}\ge1+h_j$. This verifies the automatic cases of
\eqref{eq:gap} stated in Section~\ref{sec:problem}.

\paragraph{The unknown lists.}
Fix $1\le i\le r$. Suppose the suffix of blocks $i+1,\ldots,r$ is
known, including all twists within it. Let $G_{>i}$ be the part of
\eqref{eq:series} with $u_1=\cdots=u_i=0$, so $G_{>r}=1$.
The ordinary residual $G_X-G_{>i}$ starts at degree $F=h_i$.
For $\ell>i$ and $k\in \mathcal J_\ell$ define
\[
 \lambda_{\ell k}=p_{i\ell}-b_{\ell-1,k}p_{i,\ell-1},\qquad
 w=\prod_{\ell>i}\prod_{k\in \mathcal J_\ell}\frac1{\lambda_{\ell k}!},
 \qquad F=1+d_i+\sum_{\ell>i,k\in \mathcal J_\ell}\lambda_{\ell k}.
\]
These are the later multiplicities, weight and degree at the first
term. Thus $d_r=h_r-1$. For $i<r$ put $H=h_{i+1}$ and let $K=h_{i+2}$
if present, zero otherwise. The adjacent list is
$\alpha_k=\lambda_{i+1,k}=A_i-b_{ik}$. Every list has maximum
$p_{i\ell}\ge1$ at position zero.
For $\ell\ge i+2$ we index $\lambda_\ell=(\lambda_{\ell k})_{k\in\mathcal J_\ell}$
by the known $b_{\ell-1,k}$, with equal values giving equal entries.
We recover $\alpha$ as a multiset and reserve one maximum for $k=0$.
At offset $e\in\NN$ the normalized coefficient is
\[
 [t^e]\frac{G_X-G_{>i}}{wt^F}
 =\frac{[t^{F+e}](G_X-G_{>i})}{w}.
\]
A predecessor of row $i$ has index $\tau<i$. A simple chain from
$\tau$ to $i$ means that rows $\tau,\ldots,i-1$ are simple.

\begin{lem}\label{lem:extract}
Fix $1\le i<r$ and consider offsets $0\le e\le E<F$ from $F$. Assume that for every
$\tau<i$ with $h_\tau-F\le E$, all rows from $\tau$ to $i-1$ are simple.
Then the normalized coefficients recover every such shift $h_\tau-F$.
They recover all lists $\lambda_\ell$ for $\ell\ge i+2$ by offset
\[
 E_0=\begin{cases}
 2K,&R_{i+1}>0,\\
 K,&R_{i+1}=0,
 \end{cases}
 \qquad E_0<H.
\]
Here the recovery statements apply through the available offsets,
with all deeper lists recovered if $E\ge E_0$. For $1\le j\le E/H$
the data also give $\prod_{k\in\mathcal J_{i+1}}(\alpha_k+j)$.
\end{lem}
\begin{proof}
Below $2F$ exactly one prefix variable $u_\tau$, $\tau\le i$, equals
one in each remaining term and all other prefix variables vanish.
For a simple chain from $\tau$ to $i$ we have $p_{\tau\ell}=1$ from
$\tau$ through $i$ and $p_{\tau\ell}=p_{i\ell}$ thereafter. All
intervening factorials are of zero or one. Thus the same later series
appears with shift $h_\tau-F$. Put
\[
 D=\{0\}\cup\{h_\tau-F:1\le\tau<i,\ h_\tau-F\le E\},\qquad
 \nu=(\nu_{i+1},\ldots,\nu_r).
\]
Through offset $E$ the series $(G_X-G_{>i})/(wt^F)$ equals
\begin{equation}\label{eq:shifts}
 \left(\sum_{\delta\in D}t^\delta\right)
 \sum_{\nu\in\NN^{r-i}}\frac{t^{\sum_{j>i}h_j\nu_j}}{\prod_{j>i}\nu_j!}
 \prod_{\ell>i,k\in \mathcal J_\ell}
 \frac{\lambda_{\ell k}!}{(\lambda_{\ell k}+Q_{\ell k}(\nu))!},
\end{equation}
where
$Q_{\ell k}(\nu)=\nu_\ell+
\sum_{i<j<\ell}\nu_j(p_{j\ell}-b_{\ell-1,k}p_{j,\ell-1})$
is known from the suffix.

Process offsets in increasing order. For a tuple whose first active
coordinate is $\nu_j=a>0$, the only factor depending on $\lambda_j$
is
\[
 C_j(a)=\prod_{k\in \mathcal J_j}\frac{\lambda_{jk}!}{(\lambda_{jk}+a)!}\qquad (a\in\NN).
\]
The term with this coordinate alone and shift zero occurs at $ah_j$.
It gives $C_j(a)$ after dividing out $1/a!$ and the later factors.
Its normalized weight is strictly between zero and one since
$\lambda_{j0}>0$.

Here is the order of recovery that makes the subtraction possible.
For $j\ge i+2$ we have $\lambda_{jk}=p_{ij}-b_{j-1,k}p_{i,j-1}$
with positive unknowns $p_{ij},p_{i,j-1}$ and known $b_{j-1,k}$. If $R_{j-1}=0$, the first product
$C_j(0)/C_j(1)$ determines the constant list. Otherwise the products
$\prod_{k\in\mathcal J_j}(\lambda_{jk}+a)=C_j(a-1)/C_j(a)$ at $a=1,2$ determine it.
Indeed, order the lists by decreasing $b_{j-1,k}$.
Two candidates have differences changing sign at most once. If distinct
and equal in the first product, their logarithms $z_k=\log(1+\lambda_{jk})$
have the same sum and cross once. Orient their differences from negative
to positive. Choose a level between the last differing lower pair and the
first differing upper pair, using the ordering of both lists.
Subtract the tangent at this level from the strictly convex function
$\log(1+\exp z)$. The result decreases below that level and increases
above it. Its sum is strictly larger on the more spread list, contradicting
equality of the second products.

Whenever two products are needed, $2h_j<h_{j-1}$ by \eqref{eq:gap}.
Thus later lists are known before the first sample for $j$. At offset
$e$, subtract all terms with earlier shifts and $ah_j<e$, using the
previously stored $C_j(a)$ and the known later factors. Among the
unshifted terms at $ah_j=e$, those with known lists can also be
subtracted. At most one sample still needs to be found, since each
deeper list is completed before the next starts. The only other
possible contribution is one for a shift starting at $e$. The integer
and fractional parts therefore identify the shift and the sample.
This induction proves all assertions, including the adjacent products
at $H,2H,\ldots$.
\end{proof}

\begin{ex}\label{ex:shift}
Take sizes $(2,1,1,1)$ and three simple scalar rows. The degrees are
$(6,4,3,2)$. After subtracting the last two blocks, the leading weight
is one and the coefficient at degree six is $3/2$.
Indeed $u=(1,0,0,0)$ contributes one and $u=(0,1,0,1)$ contributes
$1/(p_{24}+1)=1/2$. The integer part detects a shift of two and the
fractional part gives $p_{24}=1$.
\end{ex}

Once the lists are known, their maxima give $p_{i\ell}$ and their sums
give $d_i$. Recover $a_{ij}$ successively by $P=I+AP$. The adjacent
list determines the $b_{ik}$ up to a permutation of non-first basis
coordinates after reserving the known zero $b_{i0}$. Such permutations
preserve the remaining fan data.

\paragraph{Comparing towers of different lengths.}
Align two towers by their common suffix. Indices refer to positions
relative to that suffix and may differ in absolute value on the two
sides. We scan toward smaller indices. The first nonsimple predecessor
is the largest $\tau<i$ with nonsimple row. A suffix is scalar if
all its nonterminal rows are scalar. In the rest of this section $M$
denotes the larger adjacent maximum of the two rows under comparison.

Suppose both have a next row $i$ and the same residual degree
$F$ and weight $w$. If the suffix contains a vector row, or if both
current rows are vector rows, the last condition of \eqref{eq:gap}
allows only simple predecessor chains below $2F$ on both sides.
Lemma~\ref{lem:extract} then gives all deeper lists, and the first $M$
adjacent products since $MH<F$. Lemma~\ref{lem:log} recovers the
adjacent list from these products, using the nodes $0,\ldots,M$.
If both current rows are scalar, only offset $E_0$ is required.
Indeed the weight then gives $(A_i!)^{d_{i+1}}$ after removing the
deeper factors. When the suffix is scalar as well, $E_0=K$ and the
first condition of \eqref{eq:gap} suffices for this extraction.

The remaining case is one scalar and one vector row above a scalar
suffix. At offset $H$ a predecessor may contribute exactly where the
adjacent products differ. We use a second set of samples to rule this out.

\begin{lem}\label{lem:mixed}
In this remaining case, agreement through $F+H+K$ is impossible.
If there is agreement through $F+H$, some preceding row on the scalar
side has size at least three.
\end{lem}
\begin{proof}
Call the sides $U$ (scalar) and $V$ (vector). Through offset $K$
Lemma~\ref{lem:extract} gives the same $p_{i\ell}$ for $\ell\ge i+2$.
On these indices write $p=(p_{i\ell})$, $s=(p_{i+1,\ell})$, and put
\[
 P_*=\prod_{\ell\ge i+2}
 \left(\frac{p_\ell!}{(p_\ell+s_\ell)!}\right)^{d_\ell},
 \qquad
 \gamma=\frac{P_*}{(1+A_i(U))^{d_{i+1}}},\qquad
 \beta=\frac{P_*}{\prod_{k\in\mathcal J_{i+1}}(1+\alpha_k(V))}.
\]
The last two numbers are the normalized contributions with just
$\nu_{i+1}=1$ on the two sides. Equality of $w$ gives
$\prod_{k\in\mathcal J_{i+1}}\alpha_k(V)!=(A_i(U)!)^{d_{i+1}}$.
The polygonal line through $(\log(j+1),\log(j!))$, $j\ge0$, has
strictly increasing slopes $\log(j+1)/\log((j+2)/(j+1))$.
A supporting line of strictly positive intermediate slope at $j=A_i(U)$
meets it only there. Since the vector list is nonconstant, averaging
shows that its mean first coordinate is strictly smaller. Thus
$\gamma<\beta\le1/2$, the upper bound using $\max\alpha_k(V)\ge1$.

On $V$ all predecessor chains appearing below $2F$ are simple.
On $U$ consider the first nonsimple predecessor $\tau$ if it starts
at offset at most $H$. By \eqref{eq:degrees} its adjacent entry is one
and any extra units must land at indices $\ell\ge i+2$, as a unit
landing earlier would cost at least $1+H$ in the gap. With
$y=(p_{\tau\ell})_{\ell\ge i+2}$, its normalized leading weight is
\[
 \varepsilon=\prod_{\ell\ge i+2}(p_\ell!/y_\ell!)^{d_\ell}\in(0,1).
\]
Indeed the intervening multiplicities are ones, with possible binary
twists from $\tau$ itself, and some later entry increases.

Below offset $H$ all contributions from common simple shifts coincide,
since the adjacent variable cannot yet be active. Comparing the first
unmatched shift therefore excludes any nonsimple predecessor there,
and the simple shifts agree. At $H$ the difference $\beta-\gamma$ is
strictly between zero and one. Thus $\tau$ must start there on $U$,
with no shift starting there on $V$, and $\varepsilon=\beta-\gamma<1/2$.
In particular $K>0$. A single extra unit landing at $j\ge i+2$ would
add $p_{j\ell}\le s_\ell$ in each later column, by the path of adjacent
entries. This would give $\varepsilon\ge P_*>\beta-\gamma$.
Hence $\tau$ has at least two extra units and $d_\tau\ge3$.

Now compare offsets through $H+K$. All rows appearing on $U$ before
$\tau$ within this range form simple chains to $\tau$, by the first
condition of \eqref{eq:gap}. On $V$ either there is no predecessor or
$F>2H$ by the second condition. If $F\le H+K$, there is no predecessor
on $V$, so there are no positive common shifts below $H$. Both adjacent maxima
are one. In this case the terms with
$u_i\ge2$ and $u_{i+1}=0$ coincide, since the lists are binary,
$d_i+\sum_{k\in\mathcal J_{i+1}}\alpha_k$ is shared and the deeper $p$ agree. All other terms
with at least two prefix units exceed the range, since the first
predecessor on $U$ starts at $F+H$.

With superscripts indicating the tower, set
\[
 \begin{aligned}
 D&=\{0\}\cup\{h_j^U-F:1\le j<i,\ 0<h_j^U-F<H\},\\
 D'&=\{0\}\cup\{h_j^U-h_\tau^U:1\le j<\tau,\ 0<h_j^U-h_\tau^U\le K\},\\
 J&=\{h_j^V-F-H:1\le j<i,\ 0<h_j^V-F-H\le K\}.
 \end{aligned}
\]
The set $D$ is common to both sides. For $x=(x_\ell)_{\ell=i+2}^r$
write $\mathcal L_x(t)$ for the second factor of \eqref{eq:shifts} with
$\nu_{i+1}=0$ and $\lambda_{\ell k}=x_\ell$ for $\ell\ge i+2$.
The adjacent ratios are then one. Cancelling common terms and
shifting down by $H$ gives
\[
 \varepsilon\Bigl(\sum_{\delta\in D}t^\delta\Bigr)\mathcal L_{p+s}(t)
 +\Bigl(\sum_{\delta\in J}t^\delta\Bigr)\mathcal L_{p}(t)
 \equiv\varepsilon\Bigl(\sum_{\delta\in D'}t^\delta\Bigr)\mathcal L_{y}(t)
 \pmod{t^{K+1}} .
\]
Indeed $K<H$, so the only positive adjacent multiplicity used on
a common shift is one. At each offset $e=1,\ldots,K$ subtract terms
already identified as in Lemma~\ref{lem:extract}. The remaining equality is
\[
 \varepsilon(\ind_D(e)+a_e)+\ind_J(e)
 =\varepsilon(\ind_{D'}(e)+a'_e),
\]
where $\ind_D(e)$ is $1$ for $e\in D$ and $0$ otherwise, and similarly
for $J,D'$. Each of $a_e,a'_e$ is zero or one normalized sample in $(0,1)$.
Since $2\varepsilon<1$, no shift in $J$ occurs. Division by $\varepsilon$
and comparison of integer and fractional parts now recover $D,D'$ in
this range and give $y=p+s$ by successive recovery of the constant lists.
This forces $\varepsilon=P_*$, a contradiction.
\end{proof}

With identical full periods we can therefore continue through identical
blocks until the towers end. If just one ends, the other's remainder is
positive. A projective space has zero residual after $J_q$, and a product
of two equal projective spaces has two shortest supports.
For an unequal product the normalized contribution at $F+q$ is one,
where $F$ is the larger factor dimension plus one and $q$ the smaller
plus one. A tower with the same period would have $h_r=q$ and
$h_{r-1}=F$. A predecessor starting before $F+q$ contradicts the gap
in the product, and one starting there must be simple by
\eqref{eq:degrees} and the extra-unit estimate. It would add one to a
strictly fractional sample. This excludes the product and proves the
rigidity assertion of Theorem~\ref{thm:tower}.

\paragraph{The first row with known block size.}
We next save one more sample when the dimension is known. In the
following argument the indices start at one even when it is applied
to a shorter tower.

\begin{lem}\label{lem:top}
Two towers in $\mcB(n,r)$ agreeing in all data except possibly the
twists from block one agree up to coordinate permutations if their periods agree through
$T(n,r)$.
\end{lem}
\begin{proof}
For $d_1=1$ the row is forced. Otherwise put
\[
 U=1+d_1h_2,\qquad \Delta=h_2-h_3,\qquad
 U-\Delta=1+(d_1-1)h_2+h_3\le T(n,r).
\]
The maximum $h_1=U$ occurs only at $a_{12}=d_1$, since
\[
 W:=U-h_1=
 \left(d_1-\sum_{j=2}^ra_{1j}\right)(h_2-1)
 +\sum_{j=3}^r a_{1j}(h_2-h_j)+R_1 .
\]
In particular $W\ge(d_1-A_1)\Delta$ and $W\ge R_1 h_2$.
Different first residual degrees $h_1$ are distinguished by $U-\Delta$ after
subtracting the common suffix. Suppose the degrees are tied.

If $W\ge h_2$, the offset $h_3$ is available. When $R_2>0$ the extra
budget $(d_1-1)(H_2-h_2)\ge H_3$ also covers $2h_3$, by
\eqref{eq:degrees}. Thus Lemma~\ref{lem:extract} recovers all deeper
lists. The adjacent lists have the same sum since $d_1$ is fixed.
Let $M$ be the larger adjacent maximum. The deficits $M-\alpha_k$
on either side sum to $D=d_2 M-\sum_{k\in\mathcal J_2}\alpha_k$. On the side attaining
$M$ this is $R_1$. Thus the shifts lie on at most $\min(M,D)+1$
consecutive nodes. By Lemma~\ref{lem:log} we need at most
$\max(0,\min(M,D)-1)$ products. They are available since
$W\ge D h_2$ and $T(n,r)-h_1\ge W-\Delta$.

If $W<h_2$, both first rows are scalar. For distinct tied rows one has
$d_1-a_{12}\ge2$ on at least one side. Indeed the losses with at most
one unit removed are $0$, $h_2-1$ and the distinct $h_2-h_j$ for $j\ge3$.
Thus $d_1\ge3$ and $2\Delta\le W<h_2$, so $h_2<2h_3$. By \eqref{eq:gap}
we have $R_2=0$. Moreover
\[
 h_1\le 1+(d_1-2)H_2+2H_3 .
\]

It suffices to know the leading weight $w$ and all lists at $j\ge4$.
The weighted sum $d_2p_{12}+d_3p_{13}$ and the product
$(p_{12}!)^{d_2}(p_{13}!)^{d_3}$ then follow from $h_1$ and $w$.
They determine $p_{12}\le p_{13}$, where the ordering follows from
$a_{23}\ge1$. Indeed increasing the first entry at fixed weighted sum
adds as many factorial factors as are removed from the second entry.
Every added factor is at most the new first entry and every removed
factor exceeds the new second entry. This strictly decreases the product.

For $r=3$ this finishes the argument. For $r\ge4$ and $R_3>0$,
$H_3-h_3\ge H_4$ and $H_2-h_2\ge H_4$ by \eqref{eq:degrees}.
Thus $T(n,r)-h_1\ge W-\Delta+(d_1-1)(H_2-h_2)+(H_3-h_3)$
covers $2h_4$. The scan of Lemma~\ref{lem:extract} then recovers the
required lists. If $R_3=0$, offset $h_4$ suffices. We check the latter
cost, with one exception resolved directly.
\begin{itemize}
\item If $d_2\ge2$, then $H_2-H_3>H_4$. The bound on $h_1$ gives
$h_1+h_4\le1+(d_1-1)H_2+H_3$.
\item If $d_2=1$ and $d_1\ge4$, replacing $(d_1,1)$ by $(d_1-1,2)$
in \eqref{eq:bound} gains $(d_1-3)H_3-1\ge H_4$.
\item If $d_1=3,d_2=1,d_3\ge2$, saturated rows using only columns
two and three have distinct degrees. One tied row therefore has an
unused unit or a unit in column four or later. It gives
$h_1+h_4\le1+2H_2+2H_4\le1+2H_2+H_3$.
\item If $d_1=3,d_2=d_3=1$, then $h_2=h_4+2$, $h_3=h_4+1$.
Replacing $(3,1,1)$ by $(2,1,2)$ gives $T(n,r)\ge4+4H_4$.
Since $U=7+3h_4$, a loss of at least three suffices. Below three the
only distinct rows with equal loss have entries $(2,0,1)$ and $(1,2,0)$
in columns two to four, all others zero. Their corresponding entries
of $P$ are $(2,2,3)$ and $(1,3,3)$. The later lists coincide since
rows two and three are simple and scalar. The factorial products from columns two
and three are $4$ and $6$, so $w$ distinguishes the rows.\qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of the threshold in Theorem~\ref{thm:tower}]
When $n=r$ every size is one and all nonterminal rows are forced.
Assume $n\ge r+1$. We first show that $T(n,r)\ge H_2$ for every tuple.
If $d_1\ge2$ this is immediate. If $d_1=1,d_2\ge2$ use
$(2,d_2-1,d_3,\ldots,d_r)$ in the maximum. If $d_1=d_2=1$, raise
$d_1$ to two by decreasing a later entry exceeding one. The new value
$H'_3$ is at least $H_3/2$ by the recurrence, so the new objective is
$2+2H'_3\ge H_2$.

Suppose the periods agree through $T(n,r)$. Compare blocks from the
end. The last degree gives $d_r$. At each step $2\le i<r$ the first
remaining degree $F=h_i$ is visible on both sides by the bound just
proved. Here $H=h_{i+1}$ and $K=h_{i+2}$ if $i+2\le r$, with $K=0$
otherwise. Each $H_j$ uses the size tuple on its own side. Write $m$
for the larger candidate for $d_i$.
Then $U=1+mH\le T(n,r)$ by applying that bound to the side with size
$m$, since $1+mH\le H_i\le H_2$ there.

If $U-F\ge H$, offset $H$ is available. In the mixed case of
Lemma~\ref{lem:mixed}, agreement to this point requires a preceding
row of size at least three. Redistributing the sizes before $i$ on
that side gives a tuple with first size at least three. Thus
$T(n,r)\ge1+2H_i+H_{i+1}\ge F+H+K$, and the lemma excludes the case.
In the other cases the deeper lists are recovered by offset $E_0<H$.
For two scalar rows the initial weight finishes the step. Otherwise
put $M=\max A_i$ over the two sides and let $S$ be the sum of the
entries in the shared deeper lists. The largest deficit sum is
\[
 D=\max_{\text{two towers}}\sum_{k\in\mathcal J_{i+1}}(M-\alpha_k)=1+m+d_{i+1}M+S-F.
\]
On the side attaining $A_i=M$ this last expression is $R_i+m-d_i$.
Thus $D H\le U-F$ by \eqref{eq:degrees}. The first $\min(M,D)$
products suffice by Lemma~\ref{lem:log}, even though the two adjacent
lists need not have the same sum. These samples satisfy
$\min(M,D)H<F$ and the last condition in \eqref{eq:gap} excludes
nonsimple predecessor chains throughout, as in the full-period proof.

If $U-F<H$, both sizes equal $m$ and both $R_i$ vanish by
\eqref{eq:degrees}. With only two blocks remaining the initial weight
determines the scalar row. Otherwise apply the near-maximum case of
Lemma~\ref{lem:top} to the shorter tower starting at $i$.
Relabel its blocks starting at one. Its rank is $r'=r-i+1$ and its
dimension is $n'=\sum_{j=i}^r d_j$. We have $T(n',r')\le T(n,r)$.
Indeed the left side is zero for $n'=r'$. Otherwise replacing the
first size $d\ge2$ in a maximizing tuple for $T(n',r')$ by $2,d-1$ increases dimension and rank by one
and increases the objective by $1+H_2-H_3$ in the old notation.
Iterate and assign any surplus dimension to the first size.
All samples used in that case have offset below $F$ and use only
deeper lists. For a scalar suffix the needed offset is at most $K$,
so the first condition of \eqref{eq:gap} allows the same extraction
in the presence of earlier rows. For a suffix containing a vector row
the last condition applies instead.
This recovers the entire suffix. The dimension gives $d_1$ and
Lemma~\ref{lem:top} proves the upper bound.

For the reverse inequality choose a maximizing tuple in \eqref{eq:bound}.
In both towers take $a_{i,i+1}=d_i$ for $2\le i<r$ and set all
other entries in these rows to zero. In the first tower take $a_{12}=d_1$.
In the second take $a_{12}=d_1-1$ and $a_{13}=1$.
Unspecified entries vanish. Both satisfy \eqref{eq:conditions} and \eqref{eq:gap} by the bandwidth
condition. All terms with $u_1=0$ coincide. The first residual degrees
are $1+d_1H_2$ and $T(n,r)$, respectively. The latter is strictly smaller
and carries a positive coefficient. The periods first differ there, so
the two varieties are nonisomorphic.

Finally the expression maximized in \eqref{eq:bound} equals
$\prod_{i=1}^r d_i+O_r(n^{r-1})$ uniformly, by expanding the recurrence.
The product is at most $(n/r)^r$ by the arithmetic--geometric mean
inequality. For all sufficiently large $n$ a tuple with entries differing
by at most one is admissible and has product $(n/r)^r+O_r(n^{r-1})$.
\end{proof}

\begin{ex}\label{ex:tower}
For $n=8$, $r=3$, the objective is
$d_1+((d_1-1)d_2+1)(1+d_3)$. At $d_1=2,3,4,5,6$ its respective maxima
over $1\le d_2\le7-d_1$ are $18,24,25,23,18$.
At $(4,2,2)$ we have $(H_2,H_3)=(7,3)$. The two first rows specified
in the proof give first residual degrees $29$ and $25$.
In the second tower the extra term has $u=(1,0,0)$ and $m=(1,3,7)$,
so the difference of the regularized coefficients at degree $25$ is
$25!/((3!)^2(7!)^2)=16\,962\,197\,091\,840\,000$.
\end{ex}

\section{A sharp test at high first degree}\label{sec:high}

\begin{proof}[Proof of Theorem~\ref{thm:recognition}\,(4)]
A primitive collection is a set of rays which does not generate a cone
although every proper subset does. By Lemma~\ref{lem:short}, $q(X)-1$
is the minimal projective bundle dimension $m(X)$ of Araujo et al.\
\cite[Definitions 2.1, 2.3 and 2.10]{ABC}. Indeed a shortest support is
a primitive collection summing to zero, and every such collection gives
a relation. In particular $q(X)\le n+1$.

The prefix in the theorem fixes the same $q=q(X)$ on both sides.
We apply \cite[Theorem 1.4, p.~4]{ABC} with $n\ge6$ and $m(X)\ge n-2$.
Each of $q=n+1$ and $q=n$ gives just one isomorphism class. For
$q=n-1$ there are eight. We use the following presentation of their
relations from \cite[Theorems 5.1 and 5.2 and proofs, pp.~24--26]{ABC}.
In each case $x_0,\ldots,x_{q-1}$ are rays with sum zero. All remaining
rays are denoted by $a,b,c$ and, where applicable, $d$ or $y$.
The table gives ordinary coefficients, with the last column displaying
$g_{2q+1}/\epsilon$ for $\epsilon=2^{1-q}$.
\[
\begin{array}{c l | c c c}
 &\text{additional relations}&g_{q+1}&g_{q+2}&g_{2q+1}/\epsilon\\ \hline
 \mathrm A &a+b+c=x_0             &0&1&0\\
 \mathrm B &a+b+c=x_0+x_1         &1&0&2\\
 \mathrm C &a+b+c=2x_0            &0&0&1\\
 \mathrm D &a+b=x_0,\ c+d=x_0     &2&0&2\\
 \mathrm E &a+b=x_0,\ c+d=x_1     &2&1&2\\
 \mathrm F &a+b=c,\ c+d=x_0       &1&1&1\\
 \mathrm G &a+b+c=x_0,\ y=a+x_0   &0&1&1\\
 \mathrm H &a+b+c=x_0,\ y=a+x_1   &1&1&2
\end{array}
\]
Here A--C have the three twist lists with nonzero parts $(1),(1,1),(2)$
over $\PP^2$. For D--F the three columns of relations in the cited
proof occur in order F, D, E. For H we interchange $x_0,x_1$.

Order the remaining rays as $(a,b,c)$ in A--C, $(a,b,c,d)$ in D--F
and $(a,b,c,y)$ in G--H. For the multiplicities shown below their
weighted sum is $\sum_{i=0}^{q-1}w_i x_i$. The symbols $e_0,\ldots,e_{q-1}$
are the standard basis of the coefficient space $\Z^q$. Since
$\sum_{i=0}^{q-1}x_i=0$ generates all relations among the $x_i$, the table
specifies a representative $w$ modulo the all-ones vector. The multiplicity
on $x_i$ is then $R-w_i$ for $R\in\Z$ with $R\ge\max_i w_i$.
Here $u,v,j\in\NN$, and paired choices are in the indicated order.
\[
\begin{array}{c l l l}
 &\text{multiplicities off the }x_i&w&\text{degree minus }qR\\ \hline
 \mathrm A &(u,u,u)&u e_0&2u\\
 \mathrm B,\mathrm C &(u,u,u)&u(e_0+e_1),\ 2u e_0 &u\\
 \mathrm D,\mathrm E &(u,u,v,v)&u e_0+v e_\sigma,\ \sigma=0,1&u+v\\
 \mathrm F &(u,u,v-u,v),\ u\le v&v e_0&u+v\\
 \mathrm G,\mathrm H &(u-j,u,u,j),\ j\le u&u e_0+j e_0,\ u e_0+j e_1&2u-j
\end{array}
\]
Indeed the displayed relations are independent and their number equals
the rank of the kernel. The free parameters off the $x_i$ are themselves
ray multiplicities, so the parametrization is integral.

Call the degree minus $qR$ the shift. For $R=1$ the only positive shifts are one and two, with all entries
binary. For $R=2$ only shift one matters through $2q+1$. Each such
term has weight $\epsilon$ if $w$ has a single nonzero entry of one
or two, and $2\epsilon$ if it has two ones. For example F uses
$(u,v)=(0,1)$, whereas H uses $(u,j)=(1,1)$. Zero shifts give the same
series $J_q$ throughout, and $R\ge3$ is out of range. This proves all
entries and shows that the three columns separate the eight cases.
The two rank-three cases F and H agree through $2q$ and first differ
at $2q+1=2n-1$.
\end{proof}

For all four parts of Theorem~\ref{thm:recognition}, equality of full
periods gives equality of dimensions by Section~\ref{sec:problem}.

\section{Reconstruction from symmetry}\label{sec:symmetry}

\paragraph{Detecting central symmetry.}
The coefficient $c_2$ counts the rays whose negatives are also rays.
Each opposite pair contributes at least two to the sum in
\eqref{eq:rate}, with equality for all pairs at $z=0$. Any unpaired
ray contributes strictly positively at a minimizer. Thus
\begin{equation}\label{eq:central}
 P_X=-P_X\quad\Longleftrightarrow\quad
 \limsup_{d\to\infty} c_d(X)^{1/d}=c_2(X).
\end{equation}
This test requires no structural assumption on the second variety.

\paragraph{The factors.}
For pseudo-symmetric $P_X$ we use the classification of Ewald
\cite[p.~50]{Ewald}, extending the centrally symmetric case of
Voskresenskii and Klyachko \cite[Theorem 6]{VK}.
Specifically, apply Nill \cite[Definitions 1.4--1.5 and Corollary 2.6]{Nill}.
The facets are basis simplices, so the hull is simplicial and reflexive
and its vertices generate the lattice. The variety is therefore a product
of projective lines and the following $2k$-dimensional factors, $k\ge1$,
listed by their rays in a basis $e_1,\ldots,e_{2k}$:
\[
 \begin{array}{c|l}
 V_k & \pm e_i,\quad \pm\sum_{i=1}^{2k} e_i\\
 U_k & \pm e_i,\quad -\sum_{i=1}^{2k} e_i .
 \end{array}
\]
Our subscript is half the dimension used as index in \cite{Nill}.
Conversely these products have opposite facets. Take a functional with
equally many signs $+1,-1$ on each even block and either sign on each
line. It and its negative expose opposite facets.

\paragraph{Recovering the multiplicities.}
Put
\[
 I_j=\sum_{a\ge0}\frac{t^{2a+j}}{a!(a+j)!},\qquad
 R_j=I_j/I_0\quad(j\ge0),\qquad F_X=G_X/I_0^{c_2(X)/2}.
\]
We work in $\Q[[t]]$, where $O(t^d)$ denotes an element of $t^d\Q[[t]]$. Since $I_0(0)=F_X(0)=1$, the
quotients and the formal logarithm
$\log F_X=\sum_{a\ge1}(-1)^{a+1}(F_X-1)^a/a$ are defined.
The ordinary series multiply across factors, and $c_2/2$ adds.
The normalization removes the projective lines. Writing $h=2k+1$,
we have
\begin{equation}\label{eq:factors}
 F_{V_k}=1+2\sum_{j\ge1}R_j^h,\qquad
 F_{U_k}=1+\sum_{j\ge1}\frac{t^j}{j!}R_j^{h-1}.
\end{equation}
For each $v$ in the list $e_1,\ldots,e_{2k},-\sum_{i=1}^{2k} e_i$ take
the multiplicity of $v$ minus that of $-v$, using zero for a missing ray.
The unique basic relation on this list forces these differences to be equal.
Let $j$ be their common absolute value. A pair with difference of magnitude $j$ contributes $I_j$. In $V_k$ either sign is allowed for $j>0$,
while in $U_k$ the unpaired ray has multiplicity $j\ge0$.

Since $R_j=t^j/j!+O(t^{j+2})$ with increments by two, the coefficients
of the formal logarithms at $h,2h$ are
\[
 \begin{array}{c|cc}
 &\log F_{V_k}&\log F_{U_k}\\ \hline
 {[t^h]}&2&1\\
 {[t^{2h}]}&2^{1-h}-2&2^{-h}-1/2
 \end{array}
\]
with determinant one. Larger indices do not contribute at either degree,
since below twice their initial odd degree they have only odd terms.
Starting at $k=1$ and subtracting the contributions of smaller indices
therefore recovers both multiplicities at every index. The remaining
opposite pairs counted by $c_2/2$ give the number of lines.
Together with \eqref{eq:central} this proves the rigidity assertions of
Theorem~\ref{thm:symmetry}.

\begin{proof}[Proof of the cutoff in Theorem~\ref{thm:symmetry}]
Write $s_{V,k}(X)$ and $s_{U,k}(X)$ for the multiplicities of $V_k$ and
$U_k$. Suppress $X$ for a single product and put
$s_V=\sum_{k\ge1}s_{V,k}$, $s_U=\sum_{k\ge1}s_{U,k}$, $m=\lfloor n/2\rfloor$.
Dimension and ray counts give
\[
 \sigma=r-n=2s_V+s_U,\qquad c_2/2=n+s_V,\qquad
 \sum_{k\ge1}(k-1)(s_{V,k}+s_{U,k})\le\ell=m-s_V-s_U .
\]
Unspent dimension is filled by lines. Thus $0\le \sigma\le2m$, and at
$\sigma=0,2m-1,2m$ there is at most one type of product.
Let $1\le \sigma\le2m-2$ and set $L_*=m-\lceil \sigma/2\rceil\ge1$.
Different $s_V$ are distinguished at degree two. Otherwise $s_V,s_U$ agree
and $\ell\le L_*$. Common normalization and taking logarithms preserve
the first difference.

For different lists of multiplicities let $k$ be the first index of
disagreement. Then $k\le\ell$, since no index exceeds $\ell+1$ and the
counts determine the last index. Put
$\delta_{V,k}=s_{V,k}(X)-s_{V,k}(Y)$ and
$\delta_{U,k}=s_{U,k}(X)-s_{U,k}(Y)$. Unless $2\delta_{V,k}+\delta_{U,k}=0$, degree
$h=2k+1$ separates the products. In case of cancellation exchange $X,Y$
if necessary so that $\delta_{V,k}>0$. Then $X$ has a $V_k$ and at least
two more $U$ factors of index above $k$ than the other side. Hence
$\ell\ge(k-1)+2k$. The determinant test separates by $2h\le2\ell+1$
except when $k=1$ and $\ell=2$.

In that case $X$ spends its entire allowance on two
$U_2$ factors. Every $U$-factor of $Y$ has index one. Exactly one of its
$V$-factors has index above one, either two or three. Thus $\delta_{V,1}=1$ and $\delta_{U,1}=-2$.
Since $R_1=t-t^3/2+O(t^5)$, index one contributes $-3+2=-1$ to the
logarithmic difference at degree five. Index two contributes zero or two.
This gives separation by $5=2\ell+1$.

Finally take $s_V=\lfloor \sigma/2\rfloor$, $s_U=\sigma-2s_V$. Choose one even factor
and compare two products in which this factor has the same type but
indices $L_*$ and $L_*+1$. Put all other indices at one and fill with
lines. Both products have the required $n,r$ and the same normalization.
By \eqref{eq:factors} they first differ at $2L_*+1$.
\end{proof}

\section{A finite test for equality of periods}\label{sec:finite}

The quantum connection gives a system whose matrix is linear in $t$.
Its constant term comes from the grading and its linear term from
quantum multiplication. A determinant bounds the order of vanishing
after passage to a scalar equation.

\begin{lem}\label{lem:order}
On the field $K=\C((t))$ of formal Laurent series put $D=t\,d/dt$ and let $D$ act entrywise on $K^b$.
Let $A,E$ be constant complex $b\times b$ matrices with $E$ diagonal
and its entries nonnegative integers. On column vectors set
$\nabla=D+tA-E$, and fix $v\in\C^b\setminus\{0\}$. Suppose $f\in\C[[t]]$
satisfies, for every finitely supported sequence $(q_j)_{j\ge0}$ in $\C[t]$,
\begin{equation}\label{eq:transfer}
 \sum_{j\ge0}q_j(t)\nabla^jv=0\quad\Longrightarrow\quad
 \sum_{j\ge0}q_j(t)D^j f=0 .
\end{equation}
If $f\ne0$, then $\ord_0f$ is at most $\binom{s}{2}$, where
locally $s=\dim_{\C(t)}\operatorname{span}_{\C(t)}\{\nabla^j v:j\ge0\}$.
\end{lem}
\begin{proof}
Set $v_j=\nabla^j v$. The first $s$ vectors $v_0,\ldots,v_{s-1}$
are independent. Indeed the first dependence gives a span stable under
$\nabla$ by the product rule, and it contains all subsequent vectors.
Each $v_j$ has polynomial entries of degree at most $j$.
Choose a nonzero $s$-row minor $\delta$ of the matrix of the first
$s$ columns. Thus $\deg\delta\le0+1+\cdots+(s-1)$.

Put $\mathcal O=\C[[t]]$ and
$W=\operatorname{span}_{K}\{v_0,\ldots,v_{s-1}\}$. There is a unique
$K$-linear map $\lambda:W\to K$ with $\lambda(v_j)=D^jf$ for $j<s$.
The relation for $v_s$ has coefficients in $\C(t)$, so clearing denominators
and applying \eqref{eq:transfer} gives $\lambda(v_s)=D^sf$ as well.
The product rule on the basis now yields
$\lambda(\nabla w)=D\lambda(w)$ for every $w\in W$.

Consider $M=W\cap\mathcal O^b$. It contains all $v_j$ and is stable under
$\nabla$. For $w\in M$, Cramer's rule on the chosen rows expresses
$\delta w$ as an $\mathcal O$-linear combination of the first $s$ columns.
If $\ord_0 f>\deg\delta$, each $D^j f$ is divisible by
$t^{\deg\delta+1}$. Since $\ord_0\delta\le\deg\delta$, this gives $\lambda(M)\subset t\mathcal O$.
As $\lambda(v)=f\ne0$, let $k\ge1$ be the least order of a nonzero
value on $M$. Since $\lambda(tM)\subseteq t^{k+1}\mathcal O$, the rule
$\ell([w])=[t^k]\lambda(w)$ defines a nonzero complex linear form on
$M/tM$. The identity $\nabla(tw)=t(\nabla w+w)$ gives an induced operator
$\bar\nabla$ on this quotient with $\ell\circ\bar\nabla=k\ell$.
Inclusion induces an injection $M/tM\hookrightarrow\mathcal O^b/t\mathcal O^b
\simeq\C^b$ since $M\cap t\mathcal O^b=tM$. Under this injection
$\bar\nabla$ is the restriction of $-E$. Its dual has the same eigenvalues,
all nonpositive, contradicting $k\ge1$.
\end{proof}

\paragraph{Applying the quantum connection.}
For $X\in\mathcal F_n$ write $H_X=\bigoplus_{k=0}^n H^{2k}(X,\C)$,
$\mathbf1_X\in H^0(X,\C)$ for the unit and $\pi_X\in H^{2n}(X,\C)$
for the class of a point. Set $(a,b)=\int_X a\cup b$ and let $E_X$
act on $H^{2k}$ by $k$. Use the endomorphism $A_X$ of small quantum multiplication
by $\mathsf c_1=c_1(TX)$ at cohomology parameter $\tau=0$,
assigning weight one to each effective class. Thus
\[
 (A_X a,b)=\sum_{\beta\ \mathrm{effective}}
 \langle \mathsf c_1,a,b\rangle_{0,3,\beta} \qquad(a,b\in H_X).
\]
The brackets denote genus-zero Gromov--Witten invariants, with the second
subscript counting markings and $\beta$ the integral curve class, here
including zero. This sum is finite for Fano $X$ and symmetric in $a,b$
\cite[Section 2.1 and (2.2.5)]{GGI}.

We derive the scalar implication we need (cf.~\cite[Remark 3.6.5]{GGI}) directly
from the fundamental solution, so that no spectral assumption on $A_X$
is needed. Put $I=\operatorname{id}_{H_X}$ and $\mu=E_X-\tfrac n2 I$. By \cite[(2.2.1) and
Proposition 2.3.1]{GGI}, there is an endomorphism series $S(z)\in\operatorname{End}(H_X)[[z^{-1}]]$ regular
at infinity, with $S(\infty)=I$, such that
\[
 \left(z\frac{d}{dz}-z^{-1}A_X+\mu\right)
 \bigl(z^{-n/2}S(z)\pi_X\bigr)=0 .
\]
For odd $n$ we adjoin $z^{1/2}$ formally. The equation holds because cup product by $\mathsf c_1$ kills $\pi_X$, and $\mu\pi_X=(n/2)\pi_X$.
Removing $z^{-n/2}$ and setting $z=-1/t$ gives
\[
 y(t)=S(-1/t)\pi_X,\qquad Dy=(tA_X+E_X-nI)y .
\]
Since $E_X$ has adjoint $nI-E_X$ by complementary degrees, each
$w\in K\otimes_\C H_X$ satisfies, with the pairing extended $K$-bilinearly,
\begin{equation}\label{eq:gauge}
 D(y,w)=(y,\nabla_X w),\qquad \nabla_X=D+tA_X-E_X .
\end{equation}

It remains to identify $(y,\mathbf1_X)$. Write $\psi$ for the first Chern
class of the cotangent line at the first marking. In a descendant bracket
$\pi_X\psi^j$ means $\operatorname{ev}_1^*(\pi_X)\psi^j$,
where $\operatorname{ev}_1$ evaluates at that marking. The descendant formula
\cite[Remark 2.3.2]{GGI} gives
\[
 (y,\mathbf1_X)=1+\sum_{\beta\ne0}\sum_{j\ge0}
 t^{j+1}\langle\pi_X\psi^j,\mathbf1_X\rangle_{0,2,\beta},
\]
over nonzero effective classes. The two signs $(-1)^{j+1}$ cancel.
For these classes the string equation \cite[pp.~1 and 5--6, (SE) and (8)]{Giv}
makes the $j=0$ term zero and replaces the bracket for $j\ge1$ by
$\langle\pi_X\psi^{j-1}\rangle_{0,1,\beta}$. This is the coefficient
linear in the descendant variable in that equation at fixed nonzero
curve class. The virtual dimension $n-2+\mathsf c_1\cdot\beta$ for one
marking requires $n+j-1=n-2+\mathsf c_1\cdot\beta$, hence $j+1=\mathsf c_1\cdot\beta$.
The result is exactly $G_X$ by \cite[Section B, (3) and Corollary C.2]{CCGK}.
Iteration of \eqref{eq:gauge} gives $(y,\nabla_X^j\mathbf1_X)=D^jG_X$.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Take $\nabla=\nabla_X\oplus\nabla_Y$ on $K\otimes_\C(H_X\oplus H_Y)$ with
a homogeneous basis in each summand, and set
$v=(\mathbf1_X,\mathbf1_Y)$. Every relation on the iterates holds in
both components. Subtraction gives \eqref{eq:transfer} for $f=G_X-G_Y$.
Lemma~\ref{lem:order} applies with $s\le b(X)+b(Y)$.
Multiplication by $d!$ preserves the first differing degree.
For $X$ of dimension $n$ and rank $r$, Section~\ref{sec:relations}
shows that $H_X$ is generated as a ring by $r$ degree-two classes.
Counting degree-$k$ monomials and applying Poincar\'e duality gives
\[
 \dim H^{2k}(X,\C)\le\binom{\min(k,n-k)+r-1}{r-1}.
\]
Summing on the two sides of $k=\lfloor n/2\rfloor$, counting the middle
term once, gives $b(X)\le V(n,r)$.

For the algorithm let $\mathcal P(n,r)$ be a list up to integral linear
isomorphism of the full-dimensional lattice polytopes in $\R^n$ with
$n+r$ vertices, zero in the interior, and the vertices of each facet
a basis of $\Z^n$. These parametrize the required isomorphism classes
and can be listed by the algorithm of \O bro
\cite[Section 1 and Theorem 5.2]{Obro}. To make finiteness explicit,
the normalized volume $n!\vol(P)$, with unit lattice cube of volume one,
equals the number of facets by joining them to zero. This number is
$b(X)$ for the associated toric variety. Indeed, by the orbit--cone
correspondence \cite[Theorem 3.2.6]{CLS}, maximal cones count point
orbits. All other orbits are positive-dimensional tori and have compactly
supported Euler characteristic zero by inclusion--exclusion. Additivity,
compactness and the vanishing of odd cohomology give the assertion.
In coordinates given by any facet basis, the absolute value of a vertex
coordinate is the absolute determinant obtained by replacing the corresponding
basis vector by the vertex. This is bounded by $n!\vol(P)$, since it is the normalized volume of a simplex inside $P$
with one vertex zero. Thus one may instead enumerate subsets of
$[-V(n,r),V(n,r)]^n\cap\Z^n$, test the displayed geometric conditions,
and remove duplicates by checking if a map between ordered facet bases
carries the entire vertex set onto the other.

For a polytope $P$ in this list let $c_d(P)$ be given by
\eqref{eq:period} on its vertices. With $\max\varnothing=0$ and
$\min\varnothing=\infty$ the exact finite formula is
\begin{equation}\label{eq:algorithm}
 N(n,r)=\max_{\substack{P,Q\in\mathcal P(n,r)\\P\ne Q}}
 \min\{d\in\NN:d\le B(n,r),\ c_d(P)\ne c_d(Q)\}.
\end{equation}
Indeed an empty inner set means equality of full periods by the bound
just proved. Otherwise the inner minimum is the first difference.
The outer maximum is exactly the least inclusive cutoff.
\end{proof}

\section{Exact cutoffs in dimensions three to eight}\label{sec:catalogue}

We evaluate the cutoff on the complete lists in
\cite[Introduction and Appendix A]{ObroTh}, using Paffenholz's
facet data \cite{Paff}. Completeness and absence of duplicates
are inputs from the classification. Our calculation concerns
the periods of the listed polytopes. Write $N_{\rm all}(n)=N(\mathcal F_n)$.

\begin{prop}\label{prop:table}
In each dimension $3\le n\le8$, the period distinguishes all members
of $\mathcal F_n$. The numbered columns give $N(n,r)$ for Picard rank $r$
as indicated. A dash denotes an empty class and zero a single
isomorphism class. No rank above $16$ occurs in this range.
\[
\setlength{\arraycolsep}{3.2pt}
\renewcommand{\arraystretch}{1.10}
\begin{array}{c|r|rr|rrrrrrrrrrrrrrrr}
 n&\#\mathcal F_n&N_{\rm all}&N_{2,*}&
 1&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16\\
 \hline
 3&18&5&5&0&4&5&4&2&-&-&-&-&-&-&-&-&-&-&-\\
 4&124&9&7&0&6&7&9&6&6&0&0&-&-&-&-&-&-&-&-\\
 5&866&11&10&0&8&9&10&9&9&6&6&2&-&-&-&-&-&-&-\\
 6&7\,622&15&13&0&11&13&15&13&13&12&9&6&7&0&0&-&-&-&-\\
 7&72\,256&23&17&0&14&18&23&20&17&14&13&11&9&7&6&2&-&-&-\\
 8&749\,892&31&21&0&18&25&31&28&25&21&20&16&13&13&9&7&7&0&0
\end{array}
\]
In particular the formula of Theorem~\ref{thm:optimal} holds throughout
this range.
\end{prop}

\begin{proof}[Calculation and verification]
In dimensions three to six read the \texttt{FACETS} property of each
file in \texttt{fano-v}$n$\texttt{d.tgz} in \cite{Paff}.
In dimensions seven and eight use the successive \texttt{FACETS}
blocks of \texttt{smooth\_fano\_}$n$\texttt{d.gz}.
Let $e_i$ be the standard basis vectors of $\Z^n$.
An inequality $b+a\cdot x\ge0$ with $b>0$ gives the ray $a/b$ in the polar
convention with lower bound $-1$. Normalize rational entries exactly.
Check integrality, distinctness, the presence of $-e_1,\ldots,-e_n$,
and the counts by number of rays in \cite[Appendix A]{ObroTh}.
The other rays $w_1,\ldots,w_r$ all have positive integral weights
$\omega_j=1+\sum_{i=1}^n w_{ji}$, where $w_{ji}$ denotes coordinate $i$.
We check these inequalities on the input.

For multiplicities $x_j$ of the other rays, the multiplicities of
$-e_i$ are forced to be $u_i=\sum_{j=1}^r x_j w_{ji}$. Hence the degree is
$\sum_{j=1}^r\omega_j x_j$. The following recursion with bound $b_0\in\NN$
enumerates each admissible tuple once. On entry to $\operatorname{visit}(j,d,u,D)$
the values $x_1,\ldots,x_{j-1}$ are fixed, with
\[
 d=\sum_{k=1}^{j-1}\omega_kx_k,\qquad
 u=\sum_{k=1}^{j-1}x_kw_k\in\Z^n,\qquad D=\prod_{k=1}^{j-1}x_k!.
\]
Intermediate coordinates of $u$ may be negative. Start with $c_d=0$
for $0\le d\le b_0$ and call $\operatorname{visit}(1,0,0,1)$.
\begin{quote}\small
$\operatorname{visit}(j,d,u,D)$\\
\hspace*{1em}If $j=r+1$, add $d!/(D\prod_{i=1}^n u_i!)$ to $c_d$ and return.\\
\hspace*{1em}For $a=0,\ldots,\lfloor(b_0-d)/\omega_j\rfloor$ let $v=u+a w_j$.\\
\hspace*{2em}Skip this $a$ if some $v_i<0$ and $w_{ki}\le0$ for every $k>j$.\\
\hspace*{2em}Otherwise call $\operatorname{visit}(j+1,d+a\omega_j,v,D\,a!)$.
\end{quote}
The skip test discards only impossible branches. At the last update
it enforces nonnegativity. Thus \eqref{eq:period} gives the resulting
coefficients, with integer divisions exact.

Group the records in each dimension by equal prefixes. Refine the
nonsingleton groups at even bounds from $6$ to $20$, then at $24$,
$28$ and $32$, stopping once all records are separated.
For instance in dimension eight the numbers of records still in
nonsingletons after bounds $20,24,28,32$ are $1642,173,6,0$.
For each record store the word $\Pi_b(X)$ at the first tested bound
$b$ where it is a singleton in its dimension. Sort the words lexicographically. No word is a prefix of
another. For each rank separately, and for the pooled list, take the
maximum over adjacent words of $\min\{d\in\NN:c_d(X)\ne c_d(Y)\}$,
taking the maximum to be zero for a singleton list. Common prefixes are
contiguous, so these maxima suffice. For $N_{2,*}$ keep the pooled
order and use adjacent pairs with at least one member of rank two.
Any rank-two member sharing a prefix has a neighbour sharing it.
A second calculation, accumulating multinomials by successive binomial
factors and comparing prefix partitions degree by degree, agreed on all
$9\,811\,524$ stored coefficients and all cutoffs.
\end{proof}

\paragraph{Two checks on sharpness.}
For dimension four, Coates, Galkin, Kasprzyk and Strangeway
\cite[Appendix A, Table 5 and its concluding comparison]{CGKS}
already distinguish the whole toric list through degree nine.
In their numbering, entries $35,88$ of rank four agree through degree
eight and have ninth coefficients $227640,212520$. Entries $94,37$
of rank three have common prefix $(1,0,0,6,24,120,90)$ and seventh
coefficients $1260,2520$. Thus our values recover comparisons in their
tables. In particular $N(4,3)=7$ whereas \eqref{eq:bound} gives
$T(4,3)=6$ from the sole tuple $(2,1,1)$. The exact tower formula
cannot hold on the full class.

In dimension eight take \texttt{FACETS} blocks $602$ and $322451$,
counting in file order from zero. Both have rank four. The rows of the
two matrices are the rays $w_1,\ldots,w_4$ in the respective blocks.
\[
\begin{pmatrix}
0&0&0&-1&0&0&1&0\\
0&0&0&-1&0&1&1&0\\
0&0&0&0&1&1&1&0\\
1&1&1&1&0&-1&-4&1
\end{pmatrix},\qquad
\begin{pmatrix}
-1&0&0&0&0&0&1&0\\
-1&0&0&0&0&1&2&0\\
0&0&0&0&0&1&1&1\\
1&1&1&1&1&3&2&3
\end{pmatrix}.
\]
The recursion through $31$ gives identical coefficients through $30$,
then $86976570364661577600000$ and $101026631731260755520000$.
Thus the largest cutoff in the table can be witnessed without processing
the whole archive.

\section{Chern numbers from a scalar period}\label{sec:transfer}

For $z\in\C^n$ write $\Phi_X(z)=\sum_{\ell=1}^{n+r}\exp\langle z,v_\ell\rangle$,
where $\langle z,v\rangle=\sum_{j=1}^n z_jv_j$ is complex linear in $z$.
The ordinary period $G_X$ is entire since $0\le c_d(X)\le(n+r)^d$
and $g_d(X)=c_d(X)/d!$.
To apply the toric Gamma class formula we must pass from a compact
torus integral to one over $\R^n$. The transfer below is a special
case of the assertion in \cite[Sections 1--4]{Long}. We give the
argument here, using the local contour change of that work with
an exponential in place of powers. This removes all nontrivial
lattice phases because the rays generate the lattice.

\begin{lem}\label{lem:real}
Let $X,Y$ have equal full periods. By Section~\ref{sec:problem} they
have the same dimension $n$ and growth rate $T$ in \eqref{eq:rate}. Then
\[
 \vol\{z\in\R^n:\Phi_X(z)\le u\}
 =\vol\{z\in\R^n:\Phi_Y(z)\le u\}\qquad(u\in\R),
\]
where a fundamental domain of $\Z^n$ has volume one.
\end{lem}
\begin{proof}
Write $F=\Phi_X$. On $\R^n$ its Hessian is positive definite since
the rays span. The function $F$ tends to infinity at least exponentially in
$\|z\|$ by the interior condition on $P_X$. Write $z_0$ for its
unique minimizer and $T=F(z_0)$. For real $s>0$ the compact integral is
\[
 G_X(s)=(2\pi)^{-n}\int_{[-\pi,\pi]^n}
             \exp\bigl(s F(z_0+i\theta)\bigr)\,d\theta ,
\]
by termwise integration of the convergent exponential series.
The real part of $F$ on this torus attains $T$ only at $\theta=0$,
since equality requires $\langle\theta,v_\ell\rangle\in2\pi\Z$
for every $\ell$ and the rays generate $\Z^n$.

Near $z_0$ take real analytic coordinates $w$ with holomorphic
inverse $z=z(w)$ such that $z(0)=z_0$ and
$F(z(w))=T+\sum_{j=1}^n w_j^2/2$.
Indeed Taylor's formula writes the difference as
$\frac12(z-z_0)^{\mathsf T}B(z)(z-z_0)$ with $B$ symmetric analytic
and $B(z_0)$ positive definite. A local analytic Cholesky factorization
$B(z)=C(z)^{\mathsf T}C(z)$ with positive diagonal of $C$ on the real
slice gives $w=C(z)(z-z_0)$.
Write $J(w)=\det z'(w)$, taking positive orientation on the real slice.

More explicitly, set $A=z'(0)$ and restrict to
$\theta=Ay$ with $\|y\|\le\delta$ for small $\delta>0$.
The rest of the torus contributes $O(e^{s (T-\eta)})$ for some $\eta>0$.
The image in $w$ coordinates is $iy+O(\|y\|^2)$.
Join it by straight segments to $iy$. On $\|y\|=\delta$ throughout
this homotopy, $\operatorname{Re}\sum_{j=1}^n w_j^2\le-\delta^2/2$ after
shrinking $\delta$. Stokes' theorem for the holomorphic volume form
$e^{s F(z)}\,dz_1\wedge\cdots\wedge dz_n$ therefore gives, decreasing
$\eta$ if needed,
\[
 (2\pi)^n e^{-s T}G_X(s)=
 \int_{\|y\|\le\delta}e^{-s \|y\|^2/2}J(iy)\,dy+O(e^{-\eta s}).
\]
The factors $i^n$ in the two parametrizations cancel.

Let $d\sigma$ be surface measure on the unit sphere $S^{n-1}$, with counting
measure for $n=1$. The convergent expansion
$\int_{S^{n-1}} J(r\omega)\,d\sigma(\omega)=\sum_{j\ge0}A_j r^{2j}$
has only even powers by symmetry. At $ir$ the coefficients acquire
signs $(-1)^j$. For fixed $m\ge0$, radial integration gives as $s\to+\infty$
\[
 (2\pi)^n e^{-s T}G_X(s)=
 \sum_{j=0}^m\frac{(-1)^j A_j}{2}
 \Gamma(n/2+j)(2/s)^{n/2+j}
 +O(s^{-n/2-m-1}).
\]
Indeed the analytic remainder is $O(r^{2m+2})$ and the omitted
Gaussian tails are exponentially small. The full period thus determines
every $A_j$, since $T$ and $n$ are known. For small $u>0$ the sublevel
volume at $T+u$ equals
\[
 \int_0^{\sqrt{2u}}r^{n-1}\sum_{j\ge0}A_j r^{2j}\,dr.
\]
This determines it for every $u>0$ by real analyticity. To see the
latter, on each real ray $z_0+r\omega$ the function is strictly
increasing for $r>0$ with positive derivative. The positive solution $R(u,\omega)$ of
$F(z_0+R\omega)=T+u$ is analytic in $u,\omega$ by implicit inversion.
By compactness its Taylor series in $u$ converges locally uniformly on
the sphere. Hence the volume
$\frac1n\int_{S^{n-1}}R(u,\omega)^n\,d\sigma(\omega)$ is analytic.
At and below the minimum the volume vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:chern}]
Let $X,Y$ have equal periods. Define $\nu_X=(\Phi_X|_{\R^n})_*dz$,
the image of Lebesgue measure. Its distribution function
$\nu_X((-\infty,u])$ is the sublevel volume in Lemma~\ref{lem:real}.
Hence $\nu_X=\nu_Y$ and their Laplace integrals
$\int_\R e^{-ts}\,d\nu_X(s)$ agree for $t>0$. Set $\lambda=-\log t$. Iritani's toric identity
\cite[Theorem 4.14]{Iri}, in the normalization of
\cite[Example 4.13 and (5.1)--(5.4)]{IriG}, gives
\[
 \int_{\R^n} e^{-t\Phi_X(z)}\,dz
   =\int_X e^{\lambda \mathsf c_1}\widehat\Gamma_X
     +O\bigl(t(1+|\lambda |^n)\bigr)\qquad(t\downarrow0).
\]
Indeed the change $x_j=e^{z_j}$ gives the positive real torus
with logarithmic measure. In \cite[Example 4.13]{IriG} we set the parameters
$\lambda_j$ of that example to zero, so every ray monomial has coefficient one.
The toric mirror theorem applies to our smooth Fano variety. In the
integral over $X$ the factor multiplying $e^{\lambda\mathsf c_1}\widehat\Gamma_X$
is a convergent cohomology series $\mathbf1_X+O(t)$, since nonzero
effective classes have positive integral anticanonical degree. The factor $e^{\lambda \mathsf c_1}$ is polynomial of degree
at most $n$. Thus the polynomials for $X$ and $Y$ agree since their
difference tends to zero at $+\infty$.

Replace $\lambda$ by $\lambda+\gamma$, where $\gamma$ is Euler's constant, to remove the linear term in the
logarithm of the Gamma class. In codimensions two and three the
remaining class has components, with $\zeta(k)=\sum_{d\ge1}d^{-k}$,
\[
 \frac{\zeta(2)}2(\mathsf c_1^2-2\mathsf c_2),\qquad
 -\frac{\zeta(3)}3(\mathsf c_1^3-3\mathsf c_1\mathsf c_2+3\mathsf c_3)
\]
by the expansion of $\log\Gamma(1+x)$
\cite[(2.1)]{IriG}. Comparing the leading coefficient and then the
coefficients of $\lambda ^{n-2}$ and $\lambda ^{n-3}$ when present proves the claims.
\end{proof}

\section{Labelled relations and scalar periods}\label{sec:limits}

The exponent $r$ suffices if each summand in \eqref{eq:period} retains
its vector of multiplicities. In the other direction, the exponent two
on the dimension of a general differential system in Lemma~\ref{lem:order}
cannot be reduced by a bound on its grading alone. We give both arguments
to isolate the remaining difficulty in scalar reconstruction.

\begin{prop}\label{prop:label}
Let $X$ have dimension $n$ and Picard rank $r$. Given $n,r$, the set
\[
 \left\{u\in\NN^{n+r}:\ \sum_{\ell=1}^{n+r}u_\ell v_\ell=0,\
                   |u|\le V(n,r)-r+1\right\}
\]
up to a common permutation of the coordinates determines $X$.
\end{prop}
\begin{proof}
Let $R:\R^{n+r}\to\R^n$ send the $\ell$th standard vector to $v_\ell$.
The cone $C=\ker R\cap\R_{\ge0}^{n+r}$ contains a
strictly positive vector by adding the relations obtained by expressing
each $-v_\ell$ in a maximal cone. Therefore it spans the full real kernel.
Slicing $C$ by $\sum_{\ell=1}^{n+r} u_\ell=1$ gives a compact polytope.
At each vertex the kernel on its support has dimension one, since otherwise
one could perturb in both directions with sum fixed. The vertices correspond to the extreme
rays of $C$, and their convex hull is the slice. It suffices to bound the primitive
integral generator on each of these rays.

Let $u$ be such a generator and let its support have $k+1$ elements,
so the corresponding columns of $R$ have rank $k$. Append $n-k$ ray generators independent modulo their span.
In the resulting $n$ by $n+1$ matrix the signed maximal minors form a
nonzero integral multiple of the primitive relation, extended by zeros.
Appending a row of ones and expanding the determinant shows that the
simplex on these $n+1$ vertices has normalized volume at least $|u|$.
Each of the remaining $r-1$ vertices increases normalized volume by at
least one when added. Indeed it lies outside the previous hull and forms
a full-dimensional lattice simplex over a simplex in a visible facet.
Thus $|u|+r-1\le n!\vol(P_X)\le V(n,r)$.

The supplied relations now span the real kernel. Intersect it with
$\Z^{n+r}$ to get the integral kernel. The quotient lattice, with the
images of the coordinate vectors, is the original lattice with its rays,
since a maximal cone supplies a basis. The hull recovers the fan.
\end{proof}

The lower pairs in Theorems~\ref{thm:two} and \ref{thm:tower} also agree
in these labelled data up to the degree before their first difference.
In the displayed presentations the unchanged relations have zero base multiplicity
in \eqref{eq:bundle} or $u_1=0$ in \eqref{eq:series}.
Thus for every fixed $r\ge2$ the exponent $r$ is sharp even with the labels retained.

\begin{prop}\label{prop:abstract}
For each integer $m\ge1$ there are data as in Lemma~\ref{lem:order} with
$b=4m+3$, diagonal entries of $E$ in $\{0,1,2\}$ and a series $f$ of order
$1+(m+1)(2m+1)$.
\end{prop}
\begin{proof}
We construct a sum over weighted walks. The first $m$ possible return
times will have total weight zero. Put $p=2m+1$. Use states $z$ of grade
zero, $a_0,\ldots,a_{2m}$ of grade one, and $b_1,\ldots,b_{2m}$ of
grade two for odd indices and one for even indices. Let $E_0$ be the
diagonal matrix of grades. Both $E_0$ and the matrix $L$ below have
size $4m+2$. Define $L$ by placing the signed rational weight of
an edge $i\to j$ at entry $(j,i)$, with all unspecified entries zero.
The following edges have unit weight.
\[
 z\to a_0,\qquad a_j\to a_{(j+1)\bmod p}\ (0\le j<p),\qquad
 b_j\to b_{j+1}\ (1\le j<2m),\qquad b_{2m}\to z .
\]
Add edges $a_{2k}\to b_{2k+1}$ of weight $\lambda_k$ for $0\le k<m$
and $a_{2m}\to z$ of weight $\lambda_m$.

Let $y=\sum_{d\ge0} y_dt^d\in\C[[t]]^{4m+2}$ solve $(D+E_0)y=tLy$ with $y_0=e_z$,
the coordinate vector at $z$. For $d\ge1$ the recurrence
$y_d=(dI+E_0)^{-1}Ly_{d-1}$ divides each edge weight at step $d$
by $d$ plus the grade of its destination. The weight of a walk is the
product of these adjusted weights. A walk first returning to $z$
last visits $a_0$ at time $x=1+\ell p$, $\ell\in\NN$, and returns at $x+p$.
Compare the last $p$ steps with following the $a$ states to $a_{2m}$
and returning with unit weight. Exiting at $a_{2k}$ changes the grade
at steps $x+2j+1$ for $k\le j<m$ from one to two. The sum over exits
therefore multiplies the nonzero reference weight by
\[
 R(x)=\sum_{k=0}^m\lambda_k
       \prod_{j=k}^{m-1}\frac{x+2j+2}{x+2j+3}.
\]
The empty product is one. With $Q(x)=\prod_{j=0}^{m-1}(x+2j+3)$,
the $m+1$ products multiplying the $\lambda_k$, each multiplied by $Q$, form a basis of
polynomials of degree at most $m$. Indeed, in a vanishing combination
of the rational functions, residues at $-3,-5,\ldots,-(2m+1)$
successively force $\lambda_0,\ldots,\lambda_{m-1}$ to vanish,
and the constant term then forces $\lambda_m=0$.
Choose the weights so that $QR=\prod_{\ell=0}^{m-1}(x-1-\ell p)$.
The first $m$ return sums vanish and the next is nonzero. Subsequent
steps from $z$ depend only on the return time and the chosen continuation.
Grouping walks by their first return thus gives
$\ord_0(e_z^{\mathsf T}y-1)=1+(m+1)p$.

Finally put $A=L^{\mathsf T}\oplus 0$, $E=E_0\oplus0$ with a
one-dimensional extra summand and take $v=(e_z,-1)$.
The functional $K^{4m+3}\to K$, $w\mapsto (y^{\mathsf T},1)w$, intertwines
$D+tA-E$ with $D$ by the product rule. Its value on $v$ is the required
$f=e_z^{\mathsf T}y-1$, so \eqref{eq:transfer} holds.
\end{proof}

This example uses cancellation between signed weights. It makes no
claim of geometric realizability. For toric Fano varieties the outstanding
problem is to control the sums of positive factorial weights after
the multiplicity vectors have been forgotten.

\paragraph{The role of smoothness.}
Belmans, Galkin and Mukhopadhyay \cite[Theorem A, (17)--(18) and (34)]{BGM}
give Laurent polynomials $f_1,f_2$ with unit coefficients and exponent sets
inequivalent under lattice isomorphisms, yet
$\CT(f_1^d)=\CT(f_2^d)$ for every $d\in\NN$.
Consider the uncoloured construction for a simple trivalent graph with coordinate
basis $(b_j)$ indexed by its edges. At each graph vertex with incident
edges $e,f,g$ take the four vectors
\[
 \sigma_e b_e+\sigma_f b_f+\sigma_g b_g,\qquad
 \sigma_i\in\{-1,1\}\ (i=e,f,g),\qquad \sigma_e\sigma_f\sigma_g=1 .
\]
Take the convex hull of all these vectors over the graph.
For an edge $e$ let $f,g$ and $h,k$ be the other edges at its two
endpoints. The face
of maximum $e$-coordinate has precisely the four vertices
\[
 b_e\pm(b_f+b_g),\qquad b_e\pm(b_h+b_k).
\]
Indeed the sign triples at each endpoint have product one, and all
other vertices of the graph contribute zero in that coordinate.
Simplicity of the graph makes the two directions independent.
This quadrilateral is impossible in a smooth Fano ray polytope, whose
facets are basis simplices. Thus these examples lie outside the smooth toric Fano class.

\paragraph{Remaining problems.}
The full period determines the dimension and the Chern numbers in
Theorem~\ref{thm:chern}. Recovery of the Picard rank remains open.
Even for rank three the strict inequality $T(4,3)<N(4,3)$ shows the need
to treat varieties beyond our tower class.
For fixed $r\ge2$ the proposed bound on $N(n,r)$ requires both
injectivity on every $\mathcal F_{n,r}$ and the following uniform estimate
for distinct periods:
\[
 \exists\,\kappa_r>0\quad\forall n\ge1\quad
 \forall X,Y\in\mathcal F_{n,r},\qquad
 \widehat G_X\ne\widehat G_Y
 \ \Longrightarrow\ \ord_0(\widehat G_X-\widehat G_Y)\le\kappa_r n^r .
\]
Theorem~\ref{thm:finite} gives exponent $2r$ for the latter estimate.
Theorem~\ref{thm:tower} rules out any exponent below $r$ for $r\ge3$.

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
The author thanks Nero Budur for pointing out connections between this work and the \emph{Loops and Mirrors} project.

\medskip
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and
check proofs, verify calculations, and draft and revise the manuscript.
The author takes full responsibility for the content of this paper.

\begingroup
\linespread{1.00}
\endgroup

\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par


\small
\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}
\setlength{\itemsep}{3.5pt plus 1pt}
\raggedright
\bibitem{ABC}
C.~Araujo, R.~Beheshti, A.-M. Castravet, K.~Jabbusch, S.~Makarova,
E.~Mazzon and N.~Viswanathan, with an appendix by W.~Reynolds,
\href{https://doi.org/10.1090/tran/9218}{The minimal projective bundle dimension and toric 2-Fano manifolds},
Trans. Amer. Math. Soc. \textbf{377} (2024), 7229--7258. \arx{2301.00883v2}.

\bibitem{BCF}
N.~C. Bonala and S.~Cupit-Foutou,
\href{https://doi.org/10.1016/j.geomphys.2024.105149}{A note on the Gromov width of toric manifolds},
J. Geom. Phys. \textbf{199} (2024), 105149. \arx{2211.04378v3}.

\bibitem{BGM}
P.~Belmans, S.~Galkin and S.~Mukhopadhyay,
\emph{Can one hear the shape of a lattice random walk?}
Preprint (2026). \arx{2610.08348v1}.

\bibitem{BILM}
N.~Budur, Intrinsic loop mirrors, preprint (2026).
\href{https://hexagonmath.org/2612.03786v1}{Hexagon~2612.03786v1}.

\bibitem{BLF}
N.~Budur, The Loop--Floer conjecture, preprint (2026).
\href{https://hexagonmath.org/2612.03789v1}{Hexagon~2612.03789v1}.

\bibitem{BLFP}
N.~Budur, The Loop--Floer conjecture: the projective case, preprint (2026).
\href{https://hexagonmath.org/2612.08970v1}{Hexagon~2612.08970v1}.

\bibitem{BMS}
Y.~Bugeaud, M.~Mignotte and S.~Siksek,
\href{https://doi.org/10.4007/annals.2006.163.969}{Classical and modular approaches to exponential Diophantine equations.
I. Fibonacci and Lucas perfect powers},
Ann. of Math. (2) \textbf{163} (2006), 969--1018. \arx{math/0403046v1}.

\bibitem{CCGK}
T.~Coates, A.~Corti, S.~Galkin and A.~Kasprzyk,
\href{https://doi.org/10.2140/gt.2016.20.103}{Quantum periods for 3-dimensional Fano manifolds},
Geom. Topol. \textbf{20} (2016), 103--256. \arx{1303.3288v3}.

\bibitem{CGKS}
T.~Coates, S.~Galkin, A.~Kasprzyk and A.~Strangeway,
\href{https://doi.org/10.1080/10586458.2018.1448018}{Quantum periods for certain four-dimensional Fano manifolds},
Exp. Math. \textbf{29} (2020), 183--221. \arx{1406.4891v3}.

\bibitem{CKV}
T.~Coates, A.~M. Kasprzyk and S.~Veneziale,
\href{https://doi.org/10.1038/s41467-023-41157-1}{Machine learning the dimension of a Fano variety},
Nature Commun. \textbf{14} (2023), 5526. \arx{2309.05473v1}.

\bibitem{CLMP}
Y.~Cho, E.~Lee, M.~Masuda and S.~Park,
\href{https://doi.org/10.1134/S0081543824040163}{$c_1$-cohomological rigidity for smooth toric Fano varieties of
Picard number two}, Proc. Steklov Inst. Math. \textbf{326} (2024),
339--351. \arx{2310.03219v1}.

\bibitem{CLS}
D.~A. Cox, J.~B. Little and H.~K. Schenck,
\href{https://doi.org/10.1090/gsm/124}{\emph{Toric Varieties}}, Graduate Studies in Mathematics \textbf{124},
American Mathematical Society, Providence, RI, 2011.

\bibitem{Ewald}
G.~Ewald, \href{https://doi.org/10.1007/BF02187895}{On the classification of toric Fano varieties},
Discrete Comput. Geom. \textbf{3} (1988), 49--54.

\bibitem{GGI}
S.~Galkin, V.~Golyshev and H.~Iritani,
\href{https://doi.org/10.1215/00127094-3476593}{Gamma classes and quantum cohomology of Fano manifolds:
Gamma conjectures}, Duke Math. J. \textbf{165} (2016), 2005--2077. \arx{1404.6407v4}.

\bibitem{Giv}
A.~B. Givental, \href{https://doi.org/10.1007/978-3-322-80236-1_4}{Symplectic geometry of Frobenius structures},
in \emph{Frobenius Manifolds}, Aspects of Mathematics \textbf{E36},
Vieweg, 2004, 91--112. \arx{math/0305409v1}.

\bibitem{HNS}
M.~Hering, B.~Nill and H.~S\"u\ss,
\href{https://doi.org/10.1017/9781108877855.001}{Stability of tangent bundles on smooth toric Picard-rank-2 varieties
and surfaces}, in \emph{Facets of Algebraic Geometry}, vol.~2,
Cambridge University Press, 2022, 1--25. \arx{1910.08848v1}.

\bibitem{HKL}
J.~Hu, H.-Z. Ke and J.~Lu,
Exponential concentration for quantum periods via mirror symmetry,
preprint (2026). \arx{2605.16051v1}.

\bibitem{Iri}
H.~Iritani, \href{https://doi.org/10.1016/j.aim.2009.05.016}{An integral structure in quantum cohomology and mirror symmetry
for toric orbifolds}, Adv. Math. \textbf{222} (2009), 1016--1079. \arx{0903.1463v3}.

\bibitem{IriG}
H.~Iritani, Mirror symmetric Gamma conjecture for Fano and Calabi--Yau
manifolds, preprint (2024). \arx{2307.15940v2}.

\bibitem{K}
P.~Kleinschmidt,
\href{https://doi.org/10.1007/BF01830946}{A classification of toric varieties with few generators},
Aequationes Math. \textbf{35} (1988), 254--266.

\bibitem{Long}
C.~D. Long, Sparse reconstruction of Laurent polynomial periods and
Mellin integrals, preprint (2026).
\href{https://hexagonmath.org/2612.02228v2}{Hexagon 2612.02228v2}.

\bibitem{Moura}
C.~Moura, \href{https://doi.org/10.1088/0951-7715/17/6/004}{On the multiplicity of hyperelliptic integrals},
Nonlinearity \textbf{17} (2004), 2057--2068. \arx{math/0312323v1}.

\bibitem{Nill}
B.~Nill, \href{https://doi.org/10.1090/conm/423/08082}{Classification of pseudo-symmetric simplicial reflexive polytopes},
in \emph{Algebraic and Geometric Combinatorics}, Contemp. Math.
\textbf{423}, American Mathematical Society, 2006, 269--282. \arx{math/0511294v2}.

\bibitem{Obro}
M.~\O bro, An algorithm for the classification of smooth Fano polytopes,
preprint (2007). \arx{0704.0049v1}.

\bibitem{ObroTh}
M.~\O bro, \emph{Classification of Smooth Fano Polytopes},
Ph.D. thesis, University of Aarhus, 2007.
\href{https://data.math.au.dk/publications/phd/2008/imf-phd-2008-moe.pdf}{University archive}.

\bibitem{Paff}
A.~Paffenholz, \emph{Smooth Reflexive Lattice Polytopes},
\href{https://polymake.org/polytopes/paffenholz/www/fano.html}{database and facet files},
dimensions 3--8, accessed 1 January 2027.

\bibitem{Suyama}
Y.~Suyama, \href{https://doi.org/10.1007/s00229-019-01168-z}{Fano generalized Bott manifolds},
Manuscripta Math. \textbf{163} (2020), 427--435. \arx{1811.06209v1}.

\bibitem{VK}
V.~E. Voskresenskii and A.~A. Klyachko,
\href{https://doi.org/10.1070/IM1985v024n02ABEH001229}{Toroidal Fano varieties and root systems},
Math. USSR-Izv. \textbf{24} (1985), 221--244.
\end{thebibliography}
\end{document}